\documentclass[12pt,a4paper,reqno]{amsart}
\pdfoutput=1
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{XCharter}% text in Charter; the mathematics stays in Computer Modern
\let\C\undefined% XCharter loads a Cyrillic encoding whose accent \C clashes with \C below
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage{booktabs,array,enumitem}
\setlist[enumerate]{font=\upshape}
\usepackage{graphicx}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=OliveGreen,urlcolor=NavyBlue]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\DeclareFontFamily{T1}{lightsf}{}
\DeclareFontShape{T1}{lightsf}{m}{n}{<-> s*[1.0] FiraSans-Book-lf-t1}{}
\DeclareMathAlphabet{\mathsf}{T1}{lightsf}{m}{n}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{1.25\baselineskip\@plus.4\baselineskip\@minus.1\baselineskip}{.5\baselineskip}%
  {\normalfont\bfseries\raggedright\def\@secnumfont{\bfseries}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}%
  \z@{1\baselineskip\@plus.3\baselineskip\@minus.1\baselineskip}{.35\baselineskip}%
  {\normalfont\itshape\raggedright}}
\makeatother

\newtheoremstyle{barplain}{0pt}{0pt}{\itshape}{0pt}{\bfseries}{}{ }%
  {\thmname{#1}\thmnumber{ #2}\thmnote{\normalfont\ (#3)}\normalfont\ \textemdash}
\newtheoremstyle{barupright}{0pt}{0pt}{\normalfont}{0pt}{\bfseries}{}{ }%
  {\thmname{#1}\thmnumber{ #2}\thmnote{\normalfont\ (#3)}\normalfont\ \textemdash}
\theoremstyle{barplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{barupright}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\tcbset{statementbar/.style={blanker,breakable,parbox=false,colupper=.,
  left=10pt,top=2pt,bottom=2pt,after upper={\par\removelastskip},
  before skip=12pt plus 3pt minus 2pt,after skip=12pt plus 3pt minus 2pt,
  borderline west={2.5pt}{0pt}{black}}}
\tcolorboxenvironment{theorem}{statementbar}
\tcolorboxenvironment{proposition}{statementbar}
\tcolorboxenvironment{lemma}{statementbar}
\tcolorboxenvironment{corollary}{statementbar}
\tcolorboxenvironment{definition}{statementbar}
\tcolorboxenvironment{example}{statementbar}
\tcolorboxenvironment{question}{statementbar}
\tcolorboxenvironment{remark}{statementbar}
\tcolorboxenvironment{remark*}{statementbar}
\makeatletter
\newenvironment{inplacefloat}[1]{\par\addvspace{\medskipamount}\def\@captype{#1}%
  \let\label\statement@label\noindent\begin{minipage}{\linewidth}}%
  {\end{minipage}\par\addvspace{\medskipamount}}
\tcbset{statement repairs/.style={before upper={%
  \let\statement@label\label
  \protected\def\label{\ifvmode\leavevmode\fi\statement@label}%
  \renewenvironment{table}[1][]{\begin{inplacefloat}{table}}{\end{inplacefloat}}%
  \renewenvironment{figure}[1][]{\begin{inplacefloat}{figure}}{\end{inplacefloat}}}}}
\makeatother
\tcbset{statementbar/.append style={statement repairs}}
\colorlet{mainshade}{black!6}
\tcbset{mainbar/.style={enhanced,breakable,parbox=false,colupper=.,
  colback=mainshade,frame hidden,boxrule=0pt,arc=0pt,outer arc=0pt,boxsep=0pt,
  left=10pt,right=8pt,top=5pt,bottom=5pt,after upper={\par\removelastskip},
  before skip=12pt plus 3pt minus 2pt,after skip=12pt plus 3pt minus 2pt,
  borderline west={2.5pt}{0pt}{black},statement repairs}}
\newenvironment{mainresult}{\tcbset{statementbar/.style={mainbar}}}{}

\crefname{theorem}{Thm.}{Thms.}
\Crefname{theorem}{Thm.}{Thms.}
\crefname{proposition}{Prop.}{Props.}
\Crefname{proposition}{Prop.}{Props.}
\crefname{lemma}{Lem.}{Lems.}
\Crefname{lemma}{Lem.}{Lems.}
\crefname{corollary}{Cor.}{Cors.}
\Crefname{corollary}{Cor.}{Cors.}
\crefname{definition}{Def.}{Defs.}
\Crefname{definition}{Def.}{Defs.}
\crefname{example}{Ex.}{Exs.}
\Crefname{example}{Ex.}{Exs.}
\crefname{remark}{Rem.}{Rems.}
\Crefname{remark}{Rem.}{Rems.}
\crefname{question}{Q.}{Qs.}
\Crefname{question}{Q.}{Qs.}
\crefname{section}{Sec.}{Secs.}
\Crefname{section}{Sec.}{Secs.}
\crefname{subsection}{Sec.}{Secs.}
\Crefname{subsection}{Sec.}{Secs.}
\crefname{subsubsection}{Sec.}{Secs.}
\Crefname{subsubsection}{Sec.}{Secs.}
\crefname{appendix}{App.}{Apps.}
\Crefname{appendix}{App.}{Apps.}
\crefname{figure}{Fig.}{Figs.}
\Crefname{figure}{Fig.}{Figs.}
\crefname{table}{Tab.}{Tabs.}
\Crefname{table}{Tab.}{Tabs.}
\crefname{equation}{Eq.}{Eqs.}
\Crefname{equation}{Eq.}{Eqs.}

\newif\ifshowllm
\showllmfalse
\ifshowllm
  \colorlet{llmcolor}{RoyalPurple}
\else
  \colorlet{llmcolor}{black}
\fi
\newcommand{\llm}[1]{{\color{llmcolor}#1}}
\colorlet{cellyes}{ForestGreen!13}%  a semidefinite lift exists
\colorlet{cellno}{BrickRed!11}%      no semidefinite lift exists
\colorlet{cellmix}{Goldenrod!22}%    depends on the cone, or open

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cC}{\mathcal C}%                the cone
\newcommand{\CP}{\mathsf{CP}}%               completely positive tensors
\newcommand{\COP}{\mathsf{COP}}%             copositive forms
\newcommand{\Lor}{\mathcal L^+}%             Lorentz cone
\newcommand{\SSp}{\mathcal S^+}%             real symmetric positive semidefinite matrices
\newcommand{\MSp}{\mathcal M^+}%             complex Hermitian positive semidefinite matrices
\newcommand{\Bose}{\mathcal B}%              cone generated by the powers of the pure states
\newcommand{\Pol}{\mathcal P}%               nonnegative polynomials on a convex body
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\spn}{\operatorname{span}}

\newcommand{\inter}{\operatorname{int}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\spec}{$^{\star}$}%              marks the entries of the tables that are spectrahedra

\title[Semidefinite representability of completely positive tensors]{\llm{\textbf{Semidefinite representability of completely positive tensors}}}
\author{Aabhas Gulati}
\address{Centrum Wiskunde \& Informatica (CWI), Science Park 123, 1098 XG Amsterdam, The Netherlands}
\email{aabhas@cwi.nl}
\author{Julius A. Zeiss}
\address{Institute for Quantum Information, RWTH Aachen University, Aachen, Germany}
\email{jzeiss@physik.rwth-aachen.de}
\hypersetup{pdftitle={Semidefinite representability of completely positive tensors},
  pdfauthor={Aabhas Gulati, Julius A. Zeiss}}
\date{\today}
\keywords{Spectrahedral shadows, semidefinite lifts, completely positive tensors, copositive forms, truncated moment problems, symmetric tensor powers of cones}

\begin{document}
\begin{abstract}
\llm{A spectrahedral shadow is a linear image of the solution set of a linear matrix inequality. For a proper convex cone $\cC$ and $n\ge2$, the completely positive tensors of order $n$ over $\cC$ form the cone $\CP_n(\cC)$ generated by the powers $v^{\otimes n}$, $v\in\cC$; its dual is the cone of the forms of degree $n$ that are nonnegative on $\cC$. We ask when $\CP_n(\cC)$ is a spectrahedral shadow. It never is if $\dim\cC\ge3$ and $n\ge4$, or if $\dim\cC\ge5$ and $n\ge3$. For $\dim\cC=3$ and $n=2$ it is one exactly when $\cC$ is semialgebraic, and for $\dim\cC=4$ and $n=3$ exactly when $\cC$ is a Lorentz cone. For polyhedral cones, Lorentz cones and the cones of real and of complex positive semidefinite matrices this gives a complete answer, which we collect in two tables with a link to the proof of every entry.}
\end{abstract}
\maketitle

% AI statement, set below the abstract.
{\small\begin{quotation}\noindent\textbf{AI statement.}\enspace The proofs in this paper were obtained with extensive use of large language models. The role of the authors was to ask increasingly difficult questions, and guide the overall structure of the manuscript. The current form of the manuscript is LLM generated, and the authors are working towards human digestible versions of the proofs in a separate manuscript. We welcome contributions from others working on the same problems.\end{quotation}}

\setcounter{tocdepth}{1}
\tableofcontents

\llm{%
\section{Introduction}\label{sec:question}

\begin{definition}[Spectrahedral shadows]\label{def:shadow}
A set $S\subseteq\R^N$ is a \emph{spectrahedron} if it is the solution set of a linear matrix inequality, that is, if there are real symmetric matrices $A_0,\dots,A_N$ of the same size with
\[
 S=\Bigl\{x\in\R^N:\ A_0+\sum_{i=1}^Nx_iA_i\succeq0\Bigr\}.
\]
It is a \emph{spectrahedral shadow} if it is the image of a spectrahedron under a linear map, that is, if
\[
 S=\Bigl\{x\in\R^N:\ \exists\,y\in\R^l:\ A_0+\sum_{i=1}^Nx_iA_i+\sum_{j=1}^ly_jB_j\succeq0\Bigr\}
\]
for real symmetric matrices $A_i,B_j$ of the same size. Such a description is called a \emph{semidefinite lift} of $S$.
\end{definition}

The spectrahedral shadows are exactly the sets over which a semidefinite program of finite size optimises; the variables $y$ are its auxiliary variables. Complex Hermitian matrices give the same two classes of sets, because $X+iY\succeq0$ if and only if $\begin{psmallmatrix}X&-Y\\Y&X\end{psmallmatrix}\succeq0$. Every spectrahedral shadow is convex and semialgebraic. The converse fails: Scheiderer \cite{Scheiderer} found convex semialgebraic sets that are not spectrahedral shadows.

\begin{definition}[Completely positive tensors]\label{def:cp}
Let $V$ be a real vector space of finite dimension and let $\cC\subset V$ be a \emph{proper cone}: a closed convex cone that is pointed and has non-empty interior. For $n\ge1$ let
\[
 \CP_n(\cC)=\cone\bigl\{v^{\otimes n}:\ v\in\cC\bigr\}\subset\Sym^n(V).
\]
Its elements are the \emph{completely positive tensors of order $n$ over $\cC$}. A form $f$ of degree $n$ on $V$ is a linear functional on $\Sym^n(V)$ through $f(v^{\otimes n})=f(v)$, and the dual cone of $\CP_n(\cC)$ is the cone
\[
 \COP_n(\cC)=\bigl\{f:\ f\text{ a form of degree }n\text{ on }V,\ f\ge0\text{ on }\cC\bigr\}
\]
of the \emph{copositive forms of degree $n$ over $\cC$}.
\end{definition}

The cone $\CP_n(\cC)$ is written $\vee^n_{\min}\cC$ in \cite{ZAG}. Three families of cones give familiar objects.
\begin{itemize}
\item \emph{Orthants.} For $\cC=\R^d_+$ the elements of $\CP_n(\R^d_+)$ are the completely positive tensors of \cite{QiXuXu}, and for $n=2$ the completely positive matrices. The dual consists of the copositive forms of degree $n$ in $d$ variables.
\item \emph{Lorentz cones.} Let $\Lor_d=\{(t,x)\in\R\times\R^d:\ t\ge\lVert x\rVert\}$. The elements of $\CP_n(\Lor_d)$ with first entry $1$ are the collections of the moments of order at most $n$ of the probability measures on the unit ball of $\R^d$. The dual consists of the polynomials of degree at most $n$ that are nonnegative on this ball.
\item \emph{Positive semidefinite matrices.} Let $\SSp_d$ and $\MSp_d$ be the cones of the positive semidefinite matrices among the real symmetric and the complex Hermitian $d\times d$ matrices. The elements of trace $1$ of $\CP_n(\MSp_d)$ are the mixtures of the states $\rho^{\otimes n}$ of $n$ independent copies of a quantum system of dimension $d$.
\end{itemize}
For $n=2$ the cones $\CP_2(\cC)$ and $\COP_2(\cC)$ are known in optimisation as the completely positive and the copositive cone over $\cC$ \cite{SturmZhang,NishijimaSymmetric}.

\begin{mainresult}
\begin{question}\label{q:main}
For which proper cones $\cC$ and which orders $n\ge2$ is the cone $\CP_n(\cC)$ of completely positive tensors a spectrahedral shadow? For which is it a spectrahedron?
\end{question}
\end{mainresult}

The question has three equivalent forms (\cref{sec:conventions}). A closed convex cone is a spectrahedral shadow if and only if its dual is one, so one may ask the same for the copositive forms $\COP_n(\cC)$. If $\cC$ is the cone over a compact convex body $K\subset\R^r$, then $\CP_n(\cC)$ is a spectrahedral shadow if and only if the set of the moments of order at most $n$ of the probability measures on $K$ is one, and if and only if the cone of the polynomials of degree at most $n$ that are nonnegative on $K$ is one. If the answer is negative, then no semidefinite program of finite size describes these sets exactly; in particular, no level of a hierarchy of semidefinite relaxations does.

\Cref{sec:answer} gives the answer and says where each part of it is proved. The proofs that concern all cones are in \cref{sec:tools,sec:bounds}, and the proofs for specific cones are in the appendices.}
\llm{%
\section{When are completely positive tensors spectrahedral shadows?}\label{sec:answer}

\Cref{tab:families} answers \cref{q:main} for the cones of \cref{sec:question}, and \cref{tab:general} collects what we know for an arbitrary proper cone. Every entry is followed by the place where it is proved. Throughout, $D=\dim\cC$ is the dimension of the cone; a base of $\cC$ has dimension $D-1$, and $\dim\Lor_d=d+1$.

\begin{table}[htb]
\color{llmcolor}
\centering
\small
\renewcommand{\arraystretch}{1.3}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
 & \multicolumn{2}{l}{spectrahedral shadow} & \multicolumn{2}{l@{}}{not a spectrahedral shadow}\\
\cmidrule(r){2-3}\cmidrule{4-5}
cone $\cC$ & orders $n$ & proof & orders $n$ & proof\\
\midrule
\multicolumn{5}{@{}l}{\emph{Polyhedral cones}}\\
$\R^d_+$,\ $d\le2$ & all $n$\spec & \cref{prop:two-dim} & -- & \\
$\R^3_+$,\ $\R^4_+$ & $n=2$\spec & \cref{prop:dnn} & $n\ge3$ & \cref{prop:ternary}\\
$\R^d_+$,\ $d\ge5$ & -- & & $n\ge2$ & \cite{BKT}, \cref{prop:poly}\\
polyhedral,\ $D\ge3$ & $n=2$ and $D\le4$ & \cref{prop:poly} & all other $n$, $D$ & \cref{prop:poly}\\
\addlinespace
\multicolumn{5}{@{}l}{\emph{Lorentz cones}}\\
$\Lor_1\cong\R^2_+$ & all $n$\spec & \cref{prop:two-dim} & -- & \\
$\Lor_2\cong\SSp_2$ & $n=2,3$\spec & Props.~\ref{prop:lorentz-two}, \ref{prop:cubic-positive} & $n\ge4$ & \cref{prop:disc}\\
$\Lor_3\cong\MSp_2$ & $n=2,3$\spec & Props.~\ref{prop:lorentz-two}, \ref{prop:cubic-positive} & $n\ge4$ & \cref{prop:disc}\\
$\Lor_d$,\ $d\ge4$ & $n=2$\spec & \cref{prop:lorentz-two} & $n\ge3$ & \cref{prop:four}\\
\addlinespace
\multicolumn{5}{@{}l}{\emph{Positive semidefinite matrices}}\\
$\SSp_d$,\ $\MSp_d$,\ $d\ge3$ & -- & & $n\ge2$ & \cref{prop:real}\\
\addlinespace
\multicolumn{5}{@{}l}{\emph{Powers of pure states}}\\
$\Bose_{2,n}$ & $n=2,3$\spec & \cref{thm:bose} & $n\ge4$ & \cref{thm:bose}\\
$\Bose_{d,n}$,\ $d\ge3$ & -- & & $n\ge2$ & \cref{thm:bose}\\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{The orders $n\ge2$ for which $\CP_n(\cC)$ is a spectrahedral shadow. A star marks the cases in which it is a spectrahedron, with an explicit linear matrix inequality in \cref{app:positive}. In the last two rows, $\Bose_{d,n}=\cone\{(\psi\psi^*)^{\otimes n}:\psi\in\C^d\}$ is the face of $\CP_n(\MSp_d)$ generated by the powers of the pure states; its elements of trace $1$ are the separable states on the symmetric subspace of $(\C^d)^{\otimes n}$.}
\label{tab:families}
\end{table}

\begin{table}[htb]
\color{llmcolor}
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.25cm}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{2.85cm}@{}}
\toprule
$D=\dim\cC$ & $n=2$ & $n=3$ & $n\ge4$\\
\midrule
$1,\ 2$ & \cellcolor{cellyes}always\spec\ (\cref{prop:two-dim}) & \cellcolor{cellyes}always\spec & \cellcolor{cellyes}always\spec\\
$3$ & \cellcolor{cellyes}exactly when $\cC$ is semialgebraic (\cref{thm:planar}) & \cellcolor{cellmix}only if the bases of $\cC$ and $\cC^\circ$ are strictly convex (\cref{thm:bounds}); yes for $\Lor_2$ and for the cone of \cref{prop:ellipses}; open in general & \cellcolor{cellno}never (\cref{thm:bounds})\\
$4$ & \cellcolor{cellmix}yes for polyhedral cones and for $\Lor_3$; open in general & \cellcolor{cellmix}exactly when $\cC\cong\Lor_3$ (\cref{thm:rigidity}) & \cellcolor{cellno}never (\cref{thm:bounds})\\
$\ge5$ & \cellcolor{cellmix}depends on $\cC$: yes for $\Lor_{D-1}$, no for $\R^D_+$ and for $\SSp_3$ & \cellcolor{cellno}never (\cref{thm:bounds}) & \cellcolor{cellno}never (\cref{thm:bounds})\\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{When is $\CP_n(\cC)$ a spectrahedral shadow, for a proper cone $\cC$ of dimension $D$? For $D\ge3$ a necessary condition at every order is that $\cC$ itself be a spectrahedral shadow (\cref{cor:monotone}). A star marks spectrahedra. Green cells: yes for every semialgebraic cone. Red cells: no for every cone. Yellow cells: the answer depends on the cone.}
\label{tab:general}
\end{table}

\subsection{Statements}
A \emph{base} of a proper cone $\cC\subset V$ is a section $\{v\in\cC:u(v)=1\}$ by a functional $u$ in the interior of the dual cone $\cC^\circ$; it is a compact convex body of dimension $D-1$. It is \emph{strictly convex} if its boundary contains no segment; this does not depend on $u$.

\begin{mainresult}
\begin{theorem}[Dimension bounds]\label{thm:bounds}
Let $\cC$ be a proper cone of dimension $D$ and let $n\ge2$.
\begin{enumerate}[label=(\roman*)]
\item\label{bd:two} If $D\le2$, then $\CP_n(\cC)$ is a spectrahedron.
\item\label{bd:quartic} If $D\ge3$ and $n\ge4$, then $\CP_n(\cC)$ is not a spectrahedral shadow.
\item\label{bd:cubic} If $D\ge5$ and $n\ge3$, then $\CP_n(\cC)$ is not a spectrahedral shadow.
\item\label{bd:strict} If $D\ge3$ and $\CP_3(\cC)$ is a spectrahedral shadow, then the bases of $\cC$ and of $\cC^\circ$ are strictly convex.
\end{enumerate}
\end{theorem}
\end{mainresult}

No assumption is made on $\cC$ beyond properness. The bounds are sharp: $\CP_3(\Lor_3)$ is a spectrahedron with $D=4$, and $\CP_2(\Lor_d)$ is a spectrahedron for every $d$. By \ref{bd:strict}, the third power distinguishes cones of the same dimension, for example $\R^3_+$ from $\Lor_2$. The next theorem settles the two cases that lie just below the bounds.

\begin{mainresult}
\begin{theorem}[The two boundary cases]\label{thm:low}
Let $\cC$ be a proper cone of dimension $D$.
\begin{enumerate}[label=(\roman*)]
\item\label{low:planar} If $D=3$, then $\CP_2(\cC)$ is a spectrahedral shadow if and only if $\cC$ is semialgebraic.
\item\label{low:rigid} If $D=4$, then $\CP_3(\cC)$ is a spectrahedral shadow if and only if $\cC$ is linearly isomorphic to the Lorentz cone $\Lor_3$.
\end{enumerate}
\end{theorem}
\end{mainresult}

Part \ref{low:rigid} is special to dimension four: in dimension three there is a cone that is not isomorphic to $\Lor_2$ and whose third power is a spectrahedral shadow (\cref{prop:ellipses}).

\begin{mainresult}
\begin{theorem}[Families]\label{thm:families}
Let $n\ge2$.
\begin{enumerate}[label=(\roman*)]
\item\label{fam:poly} For a proper polyhedral cone $\cC$ of dimension $D$, $\CP_n(\cC)$ is a spectrahedral shadow if and only if $D\le2$, or $n=2$ and $D\le4$. For the orthants $\R^d_+$ it is a spectrahedron in these cases.
\item\label{fam:lorentz} $\CP_n(\Lor_d)$ is a spectrahedral shadow if and only if $d=1$, or $n=2$, or $n=3$ and $d\le3$. In these cases it is a spectrahedron.
\item\label{fam:psd} $\CP_n(\SSp_d)$ and $\CP_n(\MSp_d)$ are spectrahedral shadows if and only if $d=1$, or $d=2$ and $n\le3$. In these cases they are spectrahedra.
\item\label{fam:bose} For $d\ge2$, the cone $\Bose_{d,n}=\cone\{(\psi\psi^*)^{\otimes n}:\psi\in\C^d\}$ is a spectrahedral shadow if and only if $d=2$ and $n\le3$. In these cases it is a spectrahedron.
\end{enumerate}
The same holds for the dual cones.
\end{theorem}
\end{mainresult}

For a compact convex body $K\subset\R^r$ let $\Pol_n(K)$ be the cone of the polynomials of degree at most $n$ in $r$ variables that are nonnegative on $K$. Applying \cref{thm:bounds} to the cone over $K$ gives the following.

\begin{corollary}[Convex bodies]\label{cor:bodies}
Let $K\subset\R^r$ be a compact convex set with non-empty interior. If $r\ge2$ and $n\ge4$, or if $r\ge4$ and $n\ge3$, then neither $\Pol_n(K)$ nor the set of the moments of order at most $n$ of the probability measures on $K$ is a spectrahedral shadow.
\end{corollary}

For $n=2$, part \ref{fam:psd} of \cref{thm:families} gives a statement about symmetric cones.

\begin{corollary}[Symmetric cones]\label{cor:symmetric}
Let $\cC$ be an irreducible symmetric cone. The completely positive cone $\CP_2(\cC)$ and the copositive cone $\COP_2(\cC)$ over $\cC$ are spectrahedral shadows if and only if the rank of $\cC$ is at most $2$.
\end{corollary}

\subsection{Where the proofs are}
\Cref{thm:bounds} is proved in \cref{sec:bounds}. The proof reduces an arbitrary cone to three specific ones, and shows that
\[
 \CP_3(\R^3_+),\qquad \CP_4(\Lor_2),\qquad \CP_3(\Lor_4)
\]
are not spectrahedral shadows (\cref{app:orthant,app:disc,app:fourball}). The tools for the reduction are in \cref{sec:tools}. \Cref{thm:low} is proved in \cref{app:planar,app:rigidity}. \Cref{thm:families} is proved in \cref{app:positive} for polyhedral and Lorentz cones, and in \cref{app:psd} for the matrix cones and for $\Bose_{d,n}$. \Cref{cor:bodies} is proved at the end of \cref{sec:bounds} and \cref{cor:symmetric} in \cref{app:psd}.

\subsection{What was known}
The following entries of the tables are in the literature.
\begin{itemize}
\item \emph{Orthants, $n=2$.} A matrix of size $d\le4$ is completely positive if and only if it is positive semidefinite with nonnegative entries \cite{diananda1962non,hall1963copositive,maxfield1962matrix}. For $d\ge5$ the cone of the copositive matrices is not a spectrahedral shadow, by a theorem of Bodirsky, Kummer and Thom \cite{BKT}.
\item \emph{Semialgebraic cones, large $n$.} By Scheiderer's theorem on Veronese images \cite[Cor.~4.24]{Scheiderer}, $\CP_n(\cC)$ is not a spectrahedral shadow if $\cC$ is semialgebraic and $D\ge4$, $n\ge4$, or $D=3$, $n\ge6$.
\item \emph{Lorentz cones.} The description of $\CP_2(\Lor_d)$ follows from the S-lemma \cite{SturmZhang}. The description of $\CP_3(\Lor_3)$ is proved in \cite{ZAG} from Hildebrand's description of the cubics that are nonnegative on the sphere \cite{HildebrandCubics}. For $d\ge5$ and $n=3$ the negative answer follows from an argument of Netzer \cite{NetzerCubics}.
\item \emph{Symmetric cones, $n=2$.} Nishijima \cite{NishijimaSymmetric} proved that $\CP_2(\cC)$ is not a spectrahedral shadow for a symmetric cone $\cC$ of rank at least $5$, and asked about the ranks $3$ and $4$. \Cref{cor:symmetric} answers this for the irreducible symmetric cones. The orthants $\R^3_+$ and $\R^4_+$ show that for reducible ones the answer can be positive.
\item \emph{Separable states.} Fawzi \cite{FawziSep} proved that the set of the separable states of a bipartite quantum system is not a spectrahedral shadow, except in the dimensions $2\times2$ and $2\times3$. Part \ref{fam:bose} of \cref{thm:families} is the analogue for the symmetric subspace.
\end{itemize}
The other entries are new. Among them are the copositive cubics in three variables, the quartics on the disc, the cubics on the ball of dimension four, and the cone generated by the products $\rho\otimes\rho$ of positive semidefinite $3\times3$ matrices. \Cref{thm:bounds,thm:low} are new also in that they need no semialgebraicity.}
\llm{%
\section{General tools}\label{sec:tools}

This section contains what is used for all cones: the standard facts on spectrahedral shadows, the passage to marginals, sections and faces, and three lemmas that turn a semidefinite lift into sums of squares and carry it to a limit of cones.

\subsection{Conventions}\label{sec:conventions}
All vector spaces are real and of finite dimension, also when they consist of Hermitian matrices. Let $\cC\subset V$ be a proper cone and $D=\dim V$. Its dual cone is $\cC^\circ=\{f\in V^\circ:\ f\ge0\text{ on }\cC\}$ in the dual space $V^\circ$; it is proper, and $(\cC^\circ)^\circ=\cC$. We fix a \emph{unit} $u\in\inter\cC^\circ$, so that $u>0$ on $\cC\setminus\{0\}$. The \emph{base} $b(\cC)=\{v\in\cC:u(v)=1\}$ is compact and convex, and $\cC=\R_+\,b(\cC)$.

\Cref{def:cp} makes sense for every convex cone $\cC$, and we use it in this generality for sections and linear images of proper cones. If $\cC$ is proper, then
\begin{equation}\label{eq:base}
 \CP_n(\cC)\cap\{u^{\otimes n}=1\}=\conv\bigl\{v^{\otimes n}:\ v\in b(\cC)\bigr\}
\end{equation}
is compact, because $u^{\otimes n}(v^{\otimes n})=u(v)^n$. Hence $\CP_n(\cC)$ is closed and pointed. It spans $\Sym^n(V)$, because a form that vanishes on a set with non-empty interior is zero. So $\CP_n(\cC)$ is a proper cone with unit $u^{\otimes n}$ and base \eqref{eq:base}, and by the bipolar theorem
\begin{equation}\label{eq:dual}
 \CP_n(\cC)^\circ=\COP_n(\cC),\qquad\COP_n(\cC)^\circ=\CP_n(\cC).
\end{equation}

\emph{Moments.} Choose coordinates on $V$ in which $u$ is the first coordinate. Then $b(\cC)=\{1\}\times K$ for a compact convex body $K\subset\R^{D-1}$, and the entries of $(1,x)^{\otimes n}$ are the monomials $x^\alpha$ with $\lvert\alpha\rvert\le n$. The base \eqref{eq:base} is therefore the set of the vectors $\bigl(\int x^\alpha\,d\mu\bigr)_{\lvert\alpha\rvert\le n}$ of the moments of the probability measures $\mu$ on $K$, and setting the first coordinate to $1$ identifies $\COP_n(\cC)$ with the cone $\Pol_n(K)$ of the polynomials of degree at most $n$ that are nonnegative on $K$.

\emph{Null coordinates.} The linear map $(t,x,s)\mapsto(t+s,\,x,\,t-s)$, with $x\in\R^{d-1}$, maps the Lorentz cone $\Lor_d$ onto
\begin{equation}\label{eq:null-coordinates}
 \bigl\{(a,x,b)\in\R\times\R^{d-1}\times\R:\ a\ge0,\ b\ge0,\ ab\ge\lVert x\rVert^2\bigr\}.
\end{equation}
In the chart $a=1$ this cone is the region $b\ge\lVert x\rVert^2$ above a paraboloid, and its boundary is the graph $b=\lVert x\rVert^2$.

\emph{Spectrahedral shadows.} We use the following standard facts, see \cite{Scheiderer,BKT}.
\begin{enumerate}[label=(S\arabic*)]
\item\label{S:image} Images and preimages of spectrahedral shadows under affine maps are spectrahedral shadows. Finite intersections, finite products and finite sums of spectrahedral shadows are spectrahedral shadows.
\item\label{S:section} The preimage of a spectrahedron under an affine map is a spectrahedron; in particular, so is its intersection with an affine subspace.
\item\label{S:dual} A closed convex cone is a spectrahedral shadow if and only if its dual cone is one \cite[Rem.~3.17]{BKT}.
\item\label{S:semialg} Spectrahedral shadows are semialgebraic, by the Tarski--Seidenberg theorem.
\item\label{S:base} A proper cone is a spectrahedral shadow if and only if its base is one.
\end{enumerate}
For \ref{S:base}, the base is an affine section of the cone. Conversely, if $b(\cC)=\{1\}\times K$ and $K=\{x:\exists y,\ A_0+\sum_ix_iA_i+\sum_jy_jB_j\succeq0\}$, then
\[
 \cC=\Bigl\{(\lambda,x):\ \lambda\ge0,\ \exists y:\ \lambda A_0+\sum_ix_iA_i+\sum_jy_jB_j\succeq0\Bigr\}.
\]
Indeed, for $\lambda>0$ the condition says $x/\lambda\in K$. For $\lambda=0$ it says that $x_0+sx\in K$ for all $x_0\in K$ and $s\ge0$, which forces $x=0$ since $K$ is bounded.

By \eqref{eq:dual}, \ref{S:dual} and \ref{S:base}, the three forms of \cref{q:main} given in \cref{sec:question} are equivalent.

\subsection{Marginals, sections, images and faces}
A functional $f\in V^\circ$ can be applied to one tensor factor of $T\in\Sym^n(V)$. The result $f(T)\in\Sym^{n-1}(V)$ satisfies $f(v^{\otimes n})=f(v)\,v^{\otimes(n-1)}$. The tensor $u^{\otimes(n-k)}(T)\in\Sym^k(V)$ is the \emph{marginal} of order $k$ of $T$.

\begin{lemma}[Heredity]\label{lem:heredity}
Let $\cC\subset V$ be a proper cone with unit $u$, and let $n\ge1$.
\begin{enumerate}[label=(\roman*)]
\item\label{her:marginal} \emph{Marginals.} $u^{\otimes(n-k)}\bigl(\CP_n(\cC)\bigr)=\CP_k(\cC)$ for $1\le k\le n$.
\item\label{her:section} \emph{Sections.} If $W\subseteq V$ is a linear subspace and $n\ge2$, then $\CP_n(\cC)\cap\Sym^n(W)=\CP_n(\cC\cap W)$.
\item\label{her:image} \emph{Images.} If $\pi:V\to V'$ is linear, then $\pi^{\otimes n}\bigl(\CP_n(\cC)\bigr)=\CP_n\bigl(\pi(\cC)\bigr)$.
\item\label{her:face} \emph{Faces.} If $f\in\COP_n(\cC)$, then $\CP_n(\cC)\cap\ker f=\cone\{v^{\otimes n}:\ v\in\cC,\ f(v)=0\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{her:marginal} and \ref{her:image}: We have $u^{\otimes(n-k)}(v^{\otimes n})=u(v)^{n-k}\,v^{\otimes k}$ and $\pi^{\otimes n}(v^{\otimes n})=\pi(v)^{\otimes n}$. Every generator of the right-hand side arises in this way, in \ref{her:marginal} because $u(v)>0$ for $v\in\cC\setminus\{0\}$.

\ref{her:section}: The inclusion $\supseteq$ is clear. Let $T=\sum_iv_i^{\otimes n}\in\Sym^n(W)$ with $v_i\in\cC\setminus\{0\}$, and let $\ell\in V^\circ$ vanish on $W$. Then
\[
 0=\bigl(\ell^{\otimes2}\otimes u^{\otimes(n-2)}\bigr)(T)=\sum_i\ell(v_i)^2\,u(v_i)^{n-2},
\]
and $u(v_i)>0$, so $\ell(v_i)=0$ for all $i$. Hence every $v_i$ lies in $W$.

\ref{her:face}: For $T=\sum_iv_i^{\otimes n}$ with $v_i\in\cC$ we have $f(T)=\sum_if(v_i)$, a sum of nonnegative numbers. It vanishes if and only if every term does.
\end{proof}

\begin{corollary}[Monotonicity]\label{cor:monotone}
Let $\cC$ be a proper cone and suppose that $\CP_n(\cC)$ is a spectrahedral shadow. Then so are
\begin{enumerate}[label=(\alph*)]
\item\label{mon:order} $\CP_k(\cC)$ for all $k\le n$; in particular $\cC=\CP_1(\cC)$, so that $\cC$ is semialgebraic;
\item\label{mon:section} $\CP_n(\cC\cap W)$ for every linear subspace $W$, if $n\ge2$;
\item\label{mon:image} $\CP_n(\pi(\cC))$ for every linear map $\pi$;
\item\label{mon:face} the face $\CP_n(\cC)\cap\ker f$ for every $f\in\COP_n(\cC)$.
\end{enumerate}
If $\CP_n(\cC)$ is a spectrahedron, then so are the cones in \ref{mon:section} and \ref{mon:face}.
\end{corollary}
\begin{proof}
\Cref{lem:heredity} with \ref{S:image}, \ref{S:section} and \ref{S:semialg}.
\end{proof}

Thus the property of \emph{not} being a spectrahedral shadow passes from an order to all larger orders, and from a linear section of a cone to the cone.

\subsection{From a lift to sums of squares}
The next lemma is the factorisation theorem of Gouveia, Parrilo and Thomas \cite{GPT} for cones, in the semialgebraic form used by Fawzi \cite[Thms.~4, 6 and 7]{FawziSep}. We give the proof, because we need the boundedness statement at the end.

\begin{lemma}[Factorisation]\label{lem:lift}
Let $K$ be a closed convex cone that is a spectrahedral shadow. Then there are a number $s$ and positive semidefinite real $s\times s$ matrices $A(v)$, $v\in K$, and $B(\ell)$, $\ell\in K^\circ$, with
\begin{equation}\label{eq:factorisation}
 \ell(v)=\Tr\bigl(A(v)B(\ell)\bigr)\qquad(v\in K,\ \ell\in K^\circ).
\end{equation}
Moreover, for every semialgebraic set $\Omega\subseteq\R^k$ and every semialgebraic map $\phi:\Omega\to K$ there is a space $U$ of semialgebraic functions on $\Omega$, of finite dimension, such that
\begin{enumerate}[label=(\roman*)]
\item\label{lift:sos} for every $\ell\in K^\circ$, the function $\ell\circ\phi$ is a sum of at most $\dim U$ squares of elements of $U$;
\item\label{lift:bounded} $U$ is spanned by functions $h$ with $h^2\le\ell\circ\phi$ for some $\ell\in K^\circ$. In particular, if $\phi$ is bounded on bounded subsets of $\Omega$, then so is every element of $U$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $K=\pi(S)$ with $S=\{w\in\R^M:\ M(w)\succeq0\}$, where $M$ is an affine map into the symmetric matrices and $\pi$ is linear. Replacing $\R^M$ by the affine hull of $S$, we may assume that $S$ has an interior point $w_0$. Let $N$ be the intersection of the kernels of the matrices $M(w)$, $w\in S$. For $w\in S$ and small $\epsilon>0$ the point $w_0-\epsilon(w-w_0)$ lies in $S$, so that
\[
 (1+\epsilon)M(w_0)=M\bigl(w_0-\epsilon(w-w_0)\bigr)+\epsilon M(w)\succeq\epsilon M(w),
\]
and therefore $\ker M(w_0)=N$. Since $M$ is affine and $S$ has interior, $N$ lies in the kernel of $M(w)$ for every $w$. Compressing all matrices to the orthogonal complement of $N$, we may assume that $M(w_0)$ is positive definite.

Let $\ell\in K^\circ$. The affine function $\ell\circ\pi$ is nonnegative on $S$, and its infimum is $0$ because $0\in K$. The semidefinite program that minimises $\ell(\pi(w))$ over $M(w)\succeq0$ is strictly feasible and bounded, so by semidefinite duality there is a matrix $B(\ell)\succeq0$ with
\[
 \ell(\pi(w))=\Tr\bigl(B(\ell)M(w)\bigr)\qquad\text{for all }w.
\]
The set $\{(v,w):\ w\in S,\ \pi(w)=v\}$ is semialgebraic, so there is a semialgebraic map $v\mapsto w(v)$ on $K$ with $w(v)\in S$ and $\pi(w(v))=v$. Put $A(v)=M(w(v))$. This gives \eqref{eq:factorisation}.

For the second part, let $R(p)=A(\phi(p))^{1/2}$ for $p\in\Omega$. Its entries are semialgebraic functions, and
\[
 \ell(\phi(p))=\Tr\bigl(R(p)B(\ell)R(p)\bigr)=\bigl\lVert R(p)B(\ell)^{1/2}\bigr\rVert_{\mathrm F}^2
\]
is the sum of the squares of the $s^2$ entries of $R(p)B(\ell)^{1/2}$. Each of these entries is a linear combination of the entries of $R$, and its square is at most $\ell\circ\phi$. Let $U$ be the span of all entries obtained in this way, for all $\ell\in K^\circ$. This proves \ref{lift:bounded}. A sum of squares $\sum_jh_j^2$ of elements of $U$ is $b^\top Gb$ for a basis $b$ of $U$ and a positive semidefinite matrix $G$ of size $\dim U$; factoring $G$ gives a sum of at most $\dim U$ squares, which proves \ref{lift:sos}.
\end{proof}

\subsection{Rescaling}
In the applications of \cref{lem:lift} the functions in $U$ are analytic near a point, and we zoom in on this point. The following lemma keeps the space of the limiting functions independent of the function that is represented. In some applications a group of variables is not rescaled.

\begin{lemma}[Rescaling]\label{lem:scale}
Let $I$ be a point or an open interval, and let $U$ be a space of finite dimension $r$ of real analytic functions on a neighbourhood of $I\times\{0\}$ in $I\times\R^b$. Write the variables as $(a,z)$, fix weights $w_1,\dots,w_b\in\{1,2,\dots\}$, and put $\delta_\epsilon z=(\epsilon^{w_1}z_1,\dots,\epsilon^{w_b}z_b)$. There is a space $\mathcal H$ of dimension $r$, consisting of functions on $I\times\R^b$ that are polynomials in $z$ with coefficients analytic in $a$, with the following property.

Let $J\subseteq I$ be open with compact closure in $I$, let $\Omega\subset\R^b$ be bounded and open, and let $p$ be a function on $J\times\Omega$. Suppose that there are $\epsilon_k\downarrow0$ and elements $h_{j,k}\in U$ with
\begin{equation}\label{eq:scale-hypothesis}
 p(a,z)=\lim_{k\to\infty}\ \sum_jh_{j,k}\bigl(a,\delta_{\epsilon_k}z\bigr)^2\qquad\text{for all }(a,z)\in J\times\Omega.
\end{equation}
Then $p=\sum_{j=1}^rH_j^2$ on $J\times\Omega$ for some $H_1,\dots,H_r\in\mathcal H$.
\end{lemma}

If $I$ is a point and $p$ is a polynomial, the conclusion is an identity between polynomials on an open set. It then holds everywhere: $p$ is a sum of squares of polynomials, and the polynomials are taken from a space that does not depend on $p$.

\begin{proof}
Expand $h\in U$ as $h(a,z)=\sum_\alpha h_\alpha(a)z^\alpha$ with coefficients analytic on $I$. Let $\ord h$ be the smallest weight $\langle w,\alpha\rangle$ of a monomial with $h_\alpha\ne0$, and let $\operatorname{in}(h)=\sum_{\langle w,\alpha\rangle=\ord h}h_\alpha(a)z^\alpha$ be the part of $h$ of this weight. It is a polynomial in $z$, because the weights are positive. The subspaces $U_m=\{h\in U:\ \ord h\ge m\}$ decrease, and their intersection is $\{0\}$. Choose a basis $h_1,\dots,h_r$ of $U$ that contains a basis of every $U_m$ modulo $U_{m+1}$, and put $m_i=\ord h_i$ and $H^\circ_i=\operatorname{in}(h_i)$. The functions $H^\circ_1,\dots,H^\circ_r$ are linearly independent: those of a fixed weight $m$ are the images of a basis of $U_m/U_{m+1}$ under the injective map that takes the part of weight $m$, and functions of different weights cannot cancel. Let $\mathcal H$ be their span. From the expansion,
\begin{equation}\label{eq:scale-limit}
 \epsilon^{-m_i}\,h_i(a,\delta_\epsilon z)\ \longrightarrow\ H^\circ_i(a,z)\qquad(\epsilon\downarrow0)
\end{equation}
uniformly on $J\times\Omega$.

Since the $H^\circ_i$ are analytic and linearly independent, there are points $P_1,\dots,P_r\in J\times\Omega$ such that the matrix $\bigl(H^\circ_i(P_l)\bigr)_{l,i}$ is invertible. By \eqref{eq:scale-limit} the matrices $E_k=\bigl(\epsilon_k^{-m_i}h_i(a_l,\delta_{\epsilon_k}z_l)\bigr)_{l,i}$, where $P_l=(a_l,z_l)$, are invertible for large $k$, with bounded inverses.

Now let $p$ satisfy \eqref{eq:scale-hypothesis}. As in the proof of \cref{lem:lift} we may assume that each sum has at most $r$ terms. Write
\[
 h_{j,k}(a,\delta_{\epsilon_k}z)=\sum_{i=1}^rc^{(k)}_{ji}\,\epsilon_k^{-m_i}h_i(a,\delta_{\epsilon_k}z).
\]
At each point $P_l$ the left-hand side is bounded in absolute value by the square root of the sum in \eqref{eq:scale-hypothesis}, which converges. Applying $E_k^{-1}$ shows that the coefficients $c^{(k)}_{ji}$ are bounded. Along a subsequence they converge to numbers $c_{ji}$, and by \eqref{eq:scale-limit} the sum in \eqref{eq:scale-hypothesis} converges to $\sum_j\bigl(\sum_ic_{ji}H^\circ_i\bigr)^2$.
\end{proof}

We use that a semialgebraic function on an open subset of $\R^k$ is analytic on a dense open subset: it is continuous outside a semialgebraic set of smaller dimension \cite[Thm.~4]{FawziSep}, its graph lies in the zero set of a nonzero polynomial, and the implicit function theorem applies where the leading coefficient and the discriminant of a square-free such polynomial do not vanish.

\subsection{Limits of linear images}
A linear map $T$ maps $\CP_n(\cC)$ onto $\CP_n(T\cC)$ (\cref{lem:heredity}). In \cref{sec:bounds} the cone of interest is only a limit of linear images of $\cC$. The next lemma transfers a lift to such a limit. Its proof normalises the matrices of \cref{lem:lift}; it does not assume that the auxiliary variables of a lift stay bounded.

\begin{lemma}[Passing to a limit]\label{lem:limits}
Let $\cC\subset V$ and $\cC'\subset V'$ be proper cones and let $n\ge1$. Suppose that there are linear maps $T_j:V\to V'$, $j\ge1$, such that
\begin{enumerate}[label=(L\arabic*)]
\item\label{lim:inner} every $v\in\cC'$ is the limit of a sequence $v_j\in T_j\cC$;
\item\label{lim:outer} if $v_{j_k}\in T_{j_k}\cC$ converges along a subsequence $j_k\to\infty$, then its limit lies in $\cC'$.
\end{enumerate}
If $\CP_n(\cC)$ is a spectrahedral shadow, then so is $\CP_n(\cC')$.
\end{lemma}
\begin{proof}
Fix norms and a unit $u'$ of $\cC'$. Let $(v_i)_{i\ge1}$ be dense in the set of the unit vectors of $\cC'$, and let $(f_l)_{l\ge1}$ be dense in the set of the forms of norm $1$ in $\COP_n(\cC')$.

\emph{Step 1.} For fixed $l$ and $\eta>0$, the form $f_l+\eta u'^n$ is nonnegative on $T_j\cC$ for all large $j$. Otherwise there are unit vectors $w_{j_k}\in T_{j_k}\cC$ on which it is negative. A subsequence converges to a unit vector $w$, which lies in $\cC'$ by \ref{lim:outer}, and $(f_l+\eta u'^n)(w)\ge\eta\,u'(w)^n>0$, a contradiction.

\emph{Step 2.} For $N\ge1$ choose $j$ so large that $f_l+u'^n/N\ge0$ on $T_j\cC$ for all $l\le N$, and, by \ref{lim:inner}, that there are $c_{i,N}\in\cC$ with $\lVert T_jc_{i,N}-v_i\rVert\le1/N$ for all $i\le N$. The forms $(f_l+u'^n/N)\circ T_j$ lie in $\COP_n(\cC)$. \Cref{lem:lift}, applied to $K=\CP_n(\cC)$, gives positive semidefinite matrices $A_{i,N}$ and $B_{l,N}$ of a size $s$ that does not depend on $N$, with
\[
 \Tr\bigl(A_{i,N}B_{l,N}\bigr)=\bigl(f_l+u'^n/N\bigr)(T_jc_{i,N})=:m^{(N)}_{il}\qquad(i,l\le N).
\]
The numbers $m^{(N)}_{il}$ are bounded by a constant $m_0$, and $m^{(N)}_{il}\to f_l(v_i)$ as $N\to\infty$.

\emph{Step 3.} We normalise the matrices. Let $S=\sum_{i\le N}2^{-i}A_{i,N}$. Its range contains the ranges of all $A_{i,N}$, so compressing all matrices to this range does not change the traces above. On this range, replace $A_{i,N}$ by $S^{-1/2}A_{i,N}S^{-1/2}$ and $B_{l,N}$ by $S^{1/2}B_{l,N}S^{1/2}$, and pad with zeros to the size $s$. The traces are again unchanged, and now
\[
 0\preceq A_{i,N}\preceq2^iI,\qquad\Tr B_{l,N}=\sum_{i\le N}2^{-i}m^{(N)}_{il}\le m_0 .
\]
A diagonal subsequence therefore converges: $A_{i,N}\to A_i$ and $B_{l,N}\to B_l$ for all $i$ and $l$, and
\begin{equation}\label{eq:limit-factorisation}
 f_l(v_i)=\Tr(A_iB_l)\qquad(i,l\ge1).
\end{equation}

\emph{Step 4.} Let
\[
 K'=\bigl\{Z\in\Sym^n(V'):\ \exists A\succeq0:\ f_l(Z)=\Tr(AB_l)\text{ for all }l\ge1\bigr\}.
\]
The linear functionals $(Z,A)\mapsto f_l(Z)-\Tr(AB_l)$ span a space of finite dimension, so finitely many of these equations imply all of them, and $K'$ is a spectrahedral shadow. It is a convex cone. If $Z\in K'$, then $f_l(Z)\ge0$ for all $l$, hence $f(Z)\ge0$ for all $f\in\COP_n(\cC')$ by density, and $Z\in\CP_n(\cC')$ by \eqref{eq:dual}. So $K'\subseteq\CP_n(\cC')$, and $v_i^{\otimes n}\in K'$ by \eqref{eq:limit-factorisation}. Since $K'$ need not be closed, it remains to show that $v^{\otimes n}\in K'$ for every unit vector $v\in\cC'$.

\emph{Step 5.} The sum of the ranges of the matrices $B_l$ is the range of $B_*=B_{l_1}+\dots+B_{l_q}$ for finitely many indices. Compressing the matrices $A_i$ to this range does not change \eqref{eq:limit-factorisation}. On this range $B_*\succeq\beta I$ for some $\beta>0$, so $\beta\Tr A_i\le\Tr(A_iB_*)=\sum_{k\le q}f_{l_k}(v_i)$, and the matrices $A_i$ are bounded. For a unit vector $v\in\cC'$ choose $v_{i_k}\to v$. A subsequence of $A_{i_k}$ converges to a matrix $A\succeq0$, and \eqref{eq:limit-factorisation} gives $f_l(v)=\Tr(AB_l)$ for all $l$. Hence $v^{\otimes n}\in K'$, and $K'=\CP_n(\cC')$.
\end{proof}

\begin{corollary}\label{cor:approx}
Let $\cC\subset V$ and $\cC'\subset V'$ be proper cones. Suppose that there are linear maps $P_j:V'\to V$ and $Q_j:V\to V'$ with $P_j\cC'\subseteq\cC$, $Q_j\cC\subseteq\cC'$ and $Q_jP_j\to\mathrm{id}_{V'}$. If $\CP_n(\cC)$ is a spectrahedral shadow, then so is $\CP_n(\cC')$.
\end{corollary}
\begin{proof}
Apply \cref{lem:limits} with $T_j=Q_j$. For $v\in\cC'$ the sequence $Q_jP_jv\in Q_j\cC$ converges to $v$, which is \ref{lim:inner}, and \ref{lim:outer} holds because $Q_j\cC\subseteq\cC'$ and $\cC'$ is closed.
\end{proof}}
\llm{%
\section{Proof of the dimension bounds}\label{sec:bounds}

We prove \cref{thm:bounds} by reducing an arbitrary proper cone to the orthant $\R^3_+$ or to a Lorentz cone. The three cones at the end of the reduction are treated in the appendices.

\begin{theorem}[Three obstructions]\label{thm:three}
The cones
\[
 \CP_3(\R^3_+),\qquad\CP_4(\Lor_2),\qquad\CP_3(\Lor_4)
\]
are not spectrahedral shadows.
\end{theorem}
\begin{proof}
\Cref{prop:ternary,prop:disc,prop:four}.
\end{proof}

In terms of moments, the three cones belong to the cubic moments on a triangle, the quartic moments on a disc, and the cubic moments on a ball of dimension four.

The reduction has two cases. If a base of $\cC$ or of $\cC^\circ$ has a segment in its boundary, then linear images of $\cC$ approximate $\R^3_+$ (\cref{lem:segment}). If the base of $\cC$ is strictly convex, then, after rescaling at a point of positive curvature, linear images of $\cC$ converge to a Lorentz cone of the same dimension (\cref{lem:curvature}).

\subsection{A segment in the boundary}
\begin{lemma}\label{lem:segment}
Let $\cC\subset V$ be a proper cone of dimension $D\ge3$. If the boundary of a base of $\cC$ or of $\cC^\circ$ contains a segment, then there are linear maps $P_j:\R^3\to V$ and $Q_j:V\to\R^3$ with $P_j\R^3_+\subseteq\cC$, $Q_j\cC\subseteq\R^3_+$ and $Q_jP_j\to\mathrm{id}$.
\end{lemma}
\begin{proof}
Suppose first that the segment lies in the boundary of a base of $\cC$, with endpoints $p_1\ne p_2$. A supporting hyperplane at its midpoint gives a nonzero $h\in\cC^\circ$ that vanishes at the midpoint, and hence at $p_1$ and $p_2$. Let $W$ be the span of $p_1$ and $p_2$. The cone $\cC\cap W$ is closed and pointed and has dimension two, so it is generated by two vectors $v_1,v_2$, which form a basis of $W$. Choose $v_3\in\cC$ with $h(v_3)=1$.

The restrictions to $W$ of the elements of $\cC^\circ$ form a convex cone whose dual cone in $W$ is $\cC\cap W$. By the bipolar theorem its closure is $(\cC\cap W)^\circ$, which contains the two coordinate functionals of the basis $v_1,v_2$. Hence there are $\ell_{1,j},\ell_{2,j}\in\cC^\circ$ with $\ell_{i,j}(v_k)\to\delta_{ik}$ for $i,k\in\{1,2\}$. Put
\[
 r_j=j\bigl(1+\ell_{1,j}(v_3)+\ell_{2,j}(v_3)\bigr),\qquad Q_jv=\bigl(\ell_{1,j}(v),\ \ell_{2,j}(v),\ r_j\,h(v)\bigr),
\]
and let $P_j$ be the map with $P_je_1=v_1$, $P_je_2=v_2$ and $P_je_3=v_3/r_j$. Then $P_j\R^3_+\subseteq\cC$ and $Q_j\cC\subseteq\R^3_+$, and
\[
 Q_jP_j=\begin{pmatrix}\ell_{1,j}(v_1)&\ell_{1,j}(v_2)&\ell_{1,j}(v_3)/r_j\\ \ell_{2,j}(v_1)&\ell_{2,j}(v_2)&\ell_{2,j}(v_3)/r_j\\ 0&0&1\end{pmatrix}\longrightarrow\mathrm{id},
\]
because $h(v_1)=h(v_2)=0$ and $0\le\ell_{i,j}(v_3)/r_j\le1/j$.

If the segment lies in the boundary of a base of $\cC^\circ$, apply the construction to $\cC^\circ$. It gives maps $P_j:\R^3\to V^\circ$ and $Q_j:V^\circ\to\R^3$. Their transposes $Q_j^\top:\R^3\to V$ and $P_j^\top:V\to\R^3$ satisfy $Q_j^\top\R^3_+\subseteq\cC$ and $P_j^\top\cC\subseteq\R^3_+$, because $\cC^{\circ\circ}=\cC$ and the orthant is self-dual, and $P_j^\top Q_j^\top=(Q_jP_j)^\top\to\mathrm{id}$.
\end{proof}

\subsection{A point of positive curvature}
\begin{lemma}\label{lem:curvature}
Let $\cC$ be a proper semialgebraic cone of dimension $D\ge3$ with a strictly convex base. Then there are invertible linear maps $T_j$ such that the cones $T_j\cC$ converge to a cone that is linearly isomorphic to $\Lor_{D-1}$, in the sense of \ref{lim:inner} and \ref{lim:outer} of \cref{lem:limits}.
\end{lemma}
\begin{proof}
Let $B\subset\R^{D-1}$ be a strictly convex base of $\cC$; it is semialgebraic.

\emph{A point of positive curvature.} By semialgebraic stratification, the boundary of $B$ contains a non-empty relatively open smooth hypersurface $\Sigma$. Every supporting hyperplane of $B$ meets $B$ in one point, so the map that sends a point of $\Sigma$ to its outer unit normal is injective. By invariance of domain its image is open in the unit sphere, and by Sard's theorem its derivative has full rank at some point. At this point the second fundamental form of $\Sigma$ is nondegenerate, and it is semidefinite by convexity, hence definite.

\emph{Coordinates.} After an affine change of coordinates this point is the origin, the supporting hyperplane there is $y=0$, and near the origin $B$ is the set
\begin{equation}\label{eq:local-graph}
 y\ge g(x),\qquad g(x)=\lVert x\rVert^2+o(\lVert x\rVert^2),\qquad x\in\R^{D-2}.
\end{equation}
There is a constant $c>0$ with $y\ge c\lVert x\rVert^2$ on all of $B$: near the origin this follows from \eqref{eq:local-graph}, and on the rest of $B$ the coordinate $y$ is bounded below by a positive constant, because the hyperplane $y=0$ meets $B$ only at the origin.

\emph{Rescaling.} Write $\cC=\cone\{(1,x,y):(x,y)\in B\}$ and put
\[
 T_\epsilon(a,x,y)=(a,\ x/\epsilon,\ y/\epsilon^2),\qquad L=\bigl\{(a,x,y):\ a\ge0,\ y\ge0,\ ay\ge\lVert x\rVert^2\bigr\}.
\]
For $a>0$, the point $(a,x,y)$ lies in $T_\epsilon\cC$ if and only if $(\epsilon x/a,\epsilon^2y/a)\in B$. If $(a,x,y)$ is an interior point of $L$, then $\epsilon^2y/a>g(\epsilon x/a)$ for small $\epsilon$ by \eqref{eq:local-graph}, so the point lies in $T_\epsilon\cC$ for all small $\epsilon$. The interior is dense in $L$, which gives \ref{lim:inner} along $\epsilon=1/j$. For \ref{lim:outer}, all points of $T_\epsilon\cC$ satisfy $a\ge0$, $y\ge0$ and $ay\ge c\lVert x\rVert^2$, by the bound above. Let $(a,x,y)$ be a limit of points $(a_k,x_k,y_k)\in T_{\epsilon_k}\cC$ with $\epsilon_k\to0$. If $a=0$, then $x=0$ and $y\ge0$, so the limit lies in $L$. If $a>0$, then the points $(\epsilon_kx_k/a_k,\epsilon_k^2y_k/a_k)$ of $B$ tend to the origin, and \eqref{eq:local-graph} gives $y/a\ge\lVert x\rVert^2/a^2$ in the limit. Finally, $L$ is the cone \eqref{eq:null-coordinates} for $d=D-1$, which is isomorphic to $\Lor_{D-1}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:bounds}}{Theorem 2.1}}
Part \ref{bd:two} is \cref{prop:two-dim}. For the other parts, let $D\ge3$ and $n\ge3$, and suppose that $\CP_n(\cC)$ is a spectrahedral shadow. By \cref{cor:monotone}\ref{mon:order}, $\cC$ is semialgebraic and $\CP_3(\cC)$ is a spectrahedral shadow.

\ref{bd:strict}: If the boundary of a base of $\cC$ or of $\cC^\circ$ contained a segment, then \cref{lem:segment,cor:approx} would make $\CP_3(\R^3_+)$ a spectrahedral shadow, contradicting \cref{thm:three}.

\ref{bd:quartic} and \ref{bd:cubic}: By \ref{bd:strict} the base of $\cC$ is strictly convex, so \cref{lem:curvature,lem:limits} show that $\CP_n(\Lor_{D-1})$ is a spectrahedral shadow. The cone $\Lor_d$ is a linear section of $\Lor_{D-1}$ for $d\le D-1$. If $n\ge4$, then $\CP_4(\Lor_2)$ is a spectrahedral shadow by \cref{cor:monotone}\ref{mon:order} and \ref{mon:section}. If $D\ge5$, then so is $\CP_3(\Lor_4)$. Both contradict \cref{thm:three}. \qed

\begin{proof}[Proof of \cref{cor:bodies}]
Let $\cC=\cone(\{1\}\times K)\subset\R^{r+1}$. It is a proper cone of dimension $D=r+1$. By \cref{sec:conventions}, the set of the moments of order at most $n$ of the probability measures on $K$ is the base of $\CP_n(\cC)$, and $\Pol_n(K)$ is its dual cone. By \ref{S:dual} and \ref{S:base} each of them is a spectrahedral shadow if and only if $\CP_n(\cC)$ is one. Apply \cref{thm:bounds}\ref{bd:quartic} and \ref{bd:cubic}.
\end{proof}

For a semialgebraic body $K$, the cases $r\ge3$, $n\ge4$ and $r=2$, $n\ge6$ of \cref{cor:bodies} are contained in \cite[Cor.~4.24]{Scheiderer}. The new cases are the quartics and quintics on planar bodies and the cubics in at least four variables, and the bodies that are not semialgebraic.}
\llm{%
\section{Open questions}\label{sec:open}

\emph{Third powers in dimension three.} By \cref{thm:bounds}\ref{bd:strict}, a third power in dimension three can only be a spectrahedral shadow if the bases of $\cC$ and of $\cC^\circ$ are strictly convex. This holds for $\Lor_2$, and also for the cone of \cref{prop:ellipses}, whose base is a union of four elliptical discs. The differential condition that forces a quadric in dimension four (\cref{lem:third}) is empty for a planar base, because a cubic form in one variable is always divisible by the square of the variable.

\begin{question}\label{q:three}
For which proper semialgebraic cones $\cC$ of dimension three, with strictly convex bases of $\cC$ and of $\cC^\circ$, is $\CP_3(\cC)$ a spectrahedral shadow?
\end{question}

\emph{Second powers in dimension at least four.} In dimension three the second power is a spectrahedral shadow for every semialgebraic cone (\cref{thm:low}). In dimension four it is one for all polyhedral cones and for the Lorentz cone. From dimension five on these two families give opposite answers.

\begin{question}\label{q:two}
Is $\CP_2(\cC)$ a spectrahedral shadow for every proper cone $\cC$ of dimension four that is a spectrahedral shadow? More generally, for which proper cones of dimension at least four is it one?
\end{question}

\emph{A single copositive cubic.} The third question is about the proof for the orthant, not about an entry of the table. By the criterion of Bodirsky, Kummer and Thom (\cref{thm:BKT}), to show that $\CP_3(\R^3_+)$ is not a spectrahedral shadow one has to produce, for every $k\ge1$, a cubic form $f$ that is nonnegative on $\R^3_+$ and such that $f(x^{2k},y^{2k},z^{2k})$ is not a sum of squares. \Cref{app:orthant} takes $f=F_t$, with $t$ small enough depending on $k$. Within this family the dependence on $k$ cannot be avoided: for every fixed $t>0$ there is some $k$ for which $F_t(x^{2k},y^{2k},z^{2k})$ is a sum of squares (\cref{cor:fixed}). For quadratic forms in five variables one form suffices for all $k$: the Horn form $H$ is nonnegative on $\R^5_+$, and $H(x_1^{k},\dots,x_5^{k})$ is not a sum of squares for any $k\ge1$ \cite[Ex.~3.4 of the preprint]{BKT}. We do not know whether a single cubic can play this role.

\begin{question}\label{q:cubic}
Is there a cubic form $f$ in three variables that is nonnegative on $\R^3_+$ and such that $f(x^{2k},y^{2k},z^{2k})$ is not a sum of squares of polynomials for any $k\ge1$?
\end{question}

A positive answer would give a proof of \cref{prop:ternary} with one witness, as the Horn form does for matrices of size five. A negative answer would mean that every copositive ternary cubic becomes a sum of squares after the substitution $x_i\mapsto x_i^{2k}$ for some $k$ that depends on the form, so that the obstruction is necessarily non-uniform. Two remarks narrow the search.
\begin{itemize}
\item It suffices to search among the extreme rays of the cone of copositive ternary cubics, which were determined by Ando \cite{AndoCubics}. Indeed, if $f=f_1+\dots+f_r$ and $f_i(x^{2k_i},y^{2k_i},z^{2k_i})$ is a sum of squares for each $i$, then $f(x^{2k},y^{2k},z^{2k})$ is a sum of squares for $k=k_1\cdots k_r$, because the substitution $x_i\mapsto x_i^{j}$ maps sums of squares to sums of squares.
\item By \cref{thm:individual}, the form $f$ is not positive on all faces in the sense of \cref{app:powers}: $f$ itself, or its restriction $f_\Phi$ to a face $\Phi$ of its Newton polytope, has a zero in the open orthant $(0,\infty)^3$.
\end{itemize}}

\appendix
\llm{%
\section{Copositive cubics in three variables}\label{app:orthant}

This appendix proves the first obstruction of \cref{thm:three}. The cone $\COP_3(\R^3_+)$ consists of the cubic forms in three variables that are nonnegative on the orthant. We use the following criterion.

\begin{theorem}[Bodirsky, Kummer and Thom \cite{BKT}]\label{thm:BKT}
Let $d,n\ge1$. The cone $\COP_n(\R^d_+)$ is a spectrahedral shadow if and only if there is an integer $k\ge1$ such that $f(x_1^{2k},\dots,x_d^{2k})$ is a sum of squares of real polynomials for every $f\in\COP_n(\R^d_+)$.
\end{theorem}

This is \cite[Thm.~3.15 and Rem.~3.16 of the preprint]{BKT}, applied to the set of the exponents of the monomials of degree $n$: the substitution $f\mapsto f(x_1^2,\dots,x_d^2)$ identifies $\COP_n(\R^d_+)$ with the cone of the polynomials that are nonnegative on $\R^d$ and are linear combinations of the monomials $x_1^{2a_1}\cdots x_d^{2a_d}$ with $a_1+\dots+a_d=n$.

\begin{proposition}\label{prop:ternary}
Neither $\CP_3(\R^3_+)$ nor $\COP_3(\R^3_+)$ is a spectrahedral shadow. Consequently $\CP_n(\R^d_+)$ is not a spectrahedral shadow for $d\ge3$ and $n\ge3$.
\end{proposition}

By \cref{thm:BKT} and \ref{S:dual} we have to show: for every even integer $m\ge2$ there is a cubic form $F$, nonnegative on $\R^3_+$, such that $F(x^m,y^m,z^m)$ is not a sum of squares. The consequence then follows from \cref{cor:monotone}\ref{mon:order} and \ref{mon:section}, since $\R^3_+$ is a linear section of $\R^d_+$.

\begin{proof}
\emph{The family.} Let $L=X-Y-Z$ and, for $t>0$,
\begin{equation}\label{eq:cubic}
 F_t(X,Y,Z)=XL^2-t\,LZ^2+t^2X^3 .
\end{equation}
This form is nonnegative on $\R^3_+$. If $L\le0$, all three terms are nonnegative. If $L>0$, then $0\le Z<X$, and
\[
 F_t\ \ge\ X\bigl(L^2-t\,LX+t^2X^2\bigr)=X\Bigl(\bigl(L-\tfrac t2X\bigr)^2+\tfrac34t^2X^2\Bigr)\ \ge\ 0 .
\]

\emph{Two restrictions.} Fix an even integer $m\ge2$ and let $G_t(x,y)=F_t(x^m,y^m,1)$. If $F_t(x^m,y^m,z^m)$ is a sum of squares, then so is $G_t$. Let $\xi(y)=(y^m+1)^{1/m}$ for $y>0$. On the real curve $x=\xi(y)$ we have $L=0$, and on the line $x=0$ we have $X=0$. Hence
\begin{equation}\label{eq:orders}
 G_t(\xi(y),y)=t^2\,(y^m+1)^3,\qquad G_t(0,y)=t\,(y^m+1).
\end{equation}
The first restriction is of order $t^2$ and the second of order $t$. The curve $x^m=y^m+1$ and the line $x=0$ do not meet in the real plane, but they meet at the complex points $(0,\zeta)$ with $\zeta^m=-1$. We fix such a $\zeta$.

\emph{Two estimates.} There is a constant $c_m$ such that every real polynomial $q$ in $x,y$ of degree at most $3m/2$ satisfies
\begin{equation}\label{eq:restriction}
 \lvert q(0,\zeta)\rvert^2\le c_m\int_1^2q(\xi(y),y)^2\,dy,\qquad
 \lvert\partial_yq(0,\zeta)\rvert^2\le c_m\int_1^2q(0,y)^2\,dy .
\end{equation}
In each inequality both sides are positive semidefinite quadratic forms in $q$ on a space of finite dimension, so it suffices to show that the left-hand side vanishes whenever the right-hand side does. In the second inequality, if the integral vanishes then $q(0,y)$ is the zero polynomial. For the first, let $\omega$ be a primitive $m$-th root of unity. The product $\prod_{j=0}^{m-1}q(\omega^jx,y)$ is invariant under $x\mapsto\omega x$, so it equals $R(x^m,y)$ for a polynomial $R$ with complex coefficients. If the integral vanishes, then $q(\xi(y),y)=0$ for $y\in[1,2]$, so the polynomial $R(y^m+1,y)$ vanishes on $[1,2]$ and is therefore zero. At $y=\zeta$ this gives $q(0,\zeta)^m=R(0,\zeta)=0$.

\emph{The contradiction.} Suppose that $G_t=\sum_jq_j^2$ with real polynomials $q_j$. The terms of highest degree of the $q_j$ cannot cancel in the sum, so $\deg q_j\le3m/2$. Differentiating the identity and evaluating at the complex point $(0,\zeta)$ gives $\partial_yG_t(0,\zeta)=2\sum_jq_j(0,\zeta)\,\partial_yq_j(0,\zeta)$. By the Cauchy--Schwarz inequality, \eqref{eq:restriction} and \eqref{eq:orders},
\begin{align*}
 \lvert\partial_yG_t(0,\zeta)\rvert^2
 &\le4\sum_j\lvert q_j(0,\zeta)\rvert^2\,\sum_j\lvert\partial_yq_j(0,\zeta)\rvert^2\\
 &\le4c_m^2\int_1^2G_t(\xi(y),y)\,dy\int_1^2G_t(0,y)\,dy
 \le4c_m^2\,(2^m+1)^4\,t^3 .
\end{align*}
On the other hand, \eqref{eq:orders} gives $\partial_yG_t(0,\zeta)=t\,m\,\zeta^{m-1}$, of absolute value $tm$. Hence $m^2t^2\le4c_m^2(2^m+1)^4t^3$, and $G_t$ is not a sum of squares for
\[
 0<t<\frac{m^2}{4c_m^2(2^m+1)^4}. \qedhere
\]
\end{proof}

The mechanism is the following. For $t=0$ the form $F_0=XL^2$ vanishes on the segment $L=0$ of the simplex. In a representation $G_t=\sum_jq_j^2$, the values of the $q_j$ at the complex point $(0,\zeta)$ are controlled by $G_t$ on the real curve $L=0$, where $G_t$ is of order $t^2$, and their derivatives along the line $x=0$ are controlled by $G_t$ on this line, where it is of order $t$. So the derivative of $G_t$ at this point would be of order $t^{3/2}$, but it is of order $t$. The same argument is used for the disc in \cref{app:disc} and for a hemisphere in \cref{lem:half}.

The proof chooses $t$ after $m$. This is enough, because a lift of the cone would give one exponent for all forms at once. That the order cannot be reversed for the family $F_t$ is shown in \cref{app:powers}.}
\llm{%
\section{Quartics on the disc}\label{app:disc}

This appendix proves the second obstruction of \cref{thm:three}. The base of $\Lor_2$ is a disc, and the dual of $\CP_n(\Lor_2)$ is the cone of the polynomials of degree at most $n$ in two variables that are nonnegative on the disc.

\begin{proposition}\label{prop:disc}
The cone $\CP_n(\Lor_2)$ is not a spectrahedral shadow for $n\ge4$. Consequently $\CP_n(\Lor_d)$ is not a spectrahedral shadow for $d\ge2$ and $n\ge4$.
\end{proposition}

By \cref{cor:monotone}\ref{mon:order} and \ref{mon:section} it suffices to treat $\CP_4(\Lor_2)$. We use the null coordinates \eqref{eq:null-coordinates}, in which $\Lor_2=\{(a,x,b):a,b\ge0,\ ab\ge x^2\}$. In the chart $a=1$ the cone is the region
\[
 P=\{(x,y)\in\R^2:\ y\ge x^2\}
\]
above a parabola. A polynomial $p$ of degree at most $4$ that is nonnegative on $P$ is the restriction to $a=1$ of a quartic form that is nonnegative on $\Lor_2$, because the points of $\Lor_2$ with $a>0$ are dense in $\Lor_2$. We write $s=y-x^2$, so that the boundary of $P$ is $s=0$.

Suppose that $\CP_4(\Lor_2)$ is a spectrahedral shadow. We apply \cref{lem:lift} to the polynomial map
\[
 \phi(x,s)=(1,\,x,\,x^2+s)^{\otimes4},\qquad(x,s)\in\Omega=\R\times(0,\infty).
\]
It gives a space $U$ of finite dimension, consisting of semialgebraic functions on $\Omega$ that are bounded on bounded sets, such that $p(x,x^2+s)$ is a sum of squares of elements of $U$ for every polynomial $p$ of degree at most $4$ that is nonnegative on $P$. The proof has three steps. The first two show that then, for one even integer $m$ and all such $p$, the polynomial $p(x,x^2+w^m)$ is a sum of squares of polynomials. The third gives polynomials $p$ for which this fails.

\subsection{Regularity at the boundary}
\begin{lemma}\label{lem:regularity}
Let $U$ be a space of finite dimension of semialgebraic functions on $\R\times(0,\infty)$ that are bounded on bounded sets. Then there are $a_0\in\R$ and an even integer $m\ge2$ such that for every $h\in U$ the function $(x,w)\mapsto h(x,w^m)$, defined for $w>0$, extends to a real analytic function on a neighbourhood of $(a_0,0)$.
\end{lemma}
\begin{proof}
It suffices to treat the elements $h$ of a basis of $U$, with a common $a_0$, and to take a common multiple of the integers $m$ at the end.

The graph of $h$ is a semialgebraic set of dimension two in $\R^3$. Hence there are a polynomial $F(x,s,v)$, of positive degree and square-free in $v$, and a semialgebraic set $E\subset\R\times(0,\infty)$ of dimension at most one, such that $F(x,s,h(x,s))=0$ outside $E$. Enlarging $E$, we may assume that $h$ is continuous outside $E$. Let $c(x,s)$ be the leading coefficient of $F$ in $v$ and $\Delta(x,s)$ its discriminant; both are nonzero polynomials. Let $e(x,s)$ be a nonzero polynomial that vanishes on $E$. Write $c\,\Delta\,e=s^\kappa\,r(x,s)$ with $r(x,0)$ not identically zero, and choose $a_0$ with $r(a_0,0)\ne0$. This excludes finitely many values of $a_0$.

On a small complex bidisc around $(a_0,0)$, the leading coefficient and the discriminant of $F$ are then powers of $s$ times units. By the Puiseux theorem with a parameter \cite[Thm.~4.1 and Rem.~4.3]{McCallumPuiseux} there is an integer $m$ such that, after the substitution $s=w^m$, the roots $v$ of $F(x,w^m,v)=0$ are functions of the form $w^{-\nu}A(x,w)$ with $\nu\ge0$ and $A$ analytic near $(a_0,0)$. For $w\ne0$ these roots are pairwise distinct. For $\lvert x-a_0\rvert<\rho$ and $0<w<\rho$, with $\rho$ small, the point $(x,w^m)$ does not lie in $E$, because $e$ does not vanish there. On this real rectangle the function $h(x,w^m)$ is continuous and is one of the roots at every point, so by connectedness it is a single root $w^{-\nu}A(x,w)$. Since $h$ is bounded near $(a_0,0)$, the coefficients of the negative powers of $w$ in the expansion of this root vanish for all real $x$ near $a_0$, and therefore identically. So $h(x,w^m)$ extends analytically across $w=0$.
\end{proof}

\subsection{Rescaling}
For $\lambda>0$ the affine map
\[
 \alpha_\lambda(x,y)=\bigl(a_0+\lambda x,\ a_0^2+2a_0\lambda x+\lambda^2y\bigr)
\]
is an automorphism of $P$: it multiplies $s=y-x^2$ by $\lambda^2$. Let $p$ be a polynomial of degree at most $4$ that is nonnegative on $P$. Then so is $p\circ\alpha_\lambda^{-1}$, and the lift gives elements $h_{j,\lambda}\in U$ with
\[
 \bigl(p\circ\alpha_\lambda^{-1}\bigr)(x',x'^2+s')=\sum_jh_{j,\lambda}(x',s')^2\qquad(s'>0).
\]
At the point $(x',x'^2+s')=\alpha_\lambda(x,x^2+s)$ we have $x'=a_0+\lambda x$ and $s'=\lambda^2s$. With $s=w^m$ and $\lambda=\epsilon^{m/2}$ this reads
\[
 p(x,x^2+w^m)=\sum_jh_{j,\epsilon}\bigl(a_0+\epsilon^{m/2}x,\ (\epsilon w)^m\bigr)^2\qquad(w>0).
\]
By \cref{lem:regularity} the functions $(x,w)\mapsto h(a_0+x,w^m)$, $h\in U$, form a space of analytic functions near the origin. \Cref{lem:scale}, with $I$ a point, the weights $(m/2,1)$ and a box $\Omega$ in the half-plane $w>0$, shows:
\begin{equation}\label{eq:disc-sos}
 \parbox{.8\textwidth}{\centering for every polynomial $p$ of degree at most $4$ that is nonnegative on $P$,\\ the polynomial $p(x,x^2+w^m)$ is a sum of squares of real polynomials.}
\end{equation}
The integer $m$ is the same for all $p$.

\subsection{Two lines}
For $t>0$ let
\[
 p_t(x,y)=(y-1)^2(x-2)^2+t\,(y-1)+t^2 .
\]
It is nonnegative on $P$: if $y\ge1$ all terms are nonnegative, and if $y<1$ then $\lvert x\rvert<1$ and $(x-2)^2>1$, so that $p_t\ge(y-1)^2+t(y-1)+t^2=(y-1+t/2)^2+3t^2/4$. The lines $y=1$ and $x=2$, on which the first term vanishes, meet outside $P$.

Let $\Delta=x^2+w^m-1$, which is $y-1$ after the substitution, and
\[
 G_t(x,w)=p_t(x,x^2+w^m)=\Delta^2(x-2)^2+t\,\Delta+t^2 .
\]
Fix $\zeta\in\C$ with $\zeta^m=-3$. The curve $\Delta=0$ and the line $x=2$ meet at the complex point $(2,\zeta)$, and
\begin{equation}\label{eq:disc-orders}
 G_t=t^2\ \text{ on }\Delta=0,\qquad G_t(2,w)=t\,(3+w^m)+t^2,\qquad\partial_wG_t(2,\zeta)=t\,m\,\zeta^{m-1}.
\end{equation}
Let $\gamma_\pm(w)=\bigl(\pm\sqrt{1-w^m},\,w\bigr)$, $0<w<1$, be the two real branches of the curve $\Delta=0$. There is a constant $c_m$ such that every real polynomial $q$ in $x,w$ of degree at most $m+1$ satisfies
\begin{equation}\label{eq:disc-restriction}
 \lvert q(2,\zeta)\rvert^2\le c_m\int_0^1\bigl(q(\gamma_+(w))^2+q(\gamma_-(w))^2\bigr)\,dw,\qquad
 \lvert\partial_wq(2,\zeta)\rvert^2\le c_m\int_0^1q(2,w)^2\,dw .
\end{equation}
As in \eqref{eq:restriction} it suffices to show that the left-hand sides vanish when the right-hand sides do. For the second inequality this is clear. For the first, divide $q$ by $\Delta$, which is monic of degree two in $x$: $q=\Delta\,q'+r_1(w)\,x+r_0(w)$. If $q$ vanishes on both branches, then the remainder vanishes at the two points $x=\pm\sqrt{1-w^m}$ for every $w\in(0,1)$, so $r_1=r_0=0$, and $q(2,\zeta)=0$ because $\Delta(2,\zeta)=0$.

Suppose now that $G_t=\sum_jq_j^2$ with real polynomials $q_j$. Since $G_t$ has degree $2m+2$, the $q_j$ have degree at most $m+1$. As in the proof of \cref{prop:ternary}, \eqref{eq:disc-restriction} and \eqref{eq:disc-orders} give, for $0<t\le1$,
\begin{align*}
 m^2\,3^{2(m-1)/m}\,t^2=\lvert\partial_wG_t(2,\zeta)\rvert^2
 &\le4c_m^2\cdot2t^2\cdot\int_0^1\bigl(t\,(3+w^m)+t^2\bigr)\,dw\\
 &\le40\,c_m^2\,t^3 .
\end{align*}
So $G_t$ is not a sum of squares for small $t>0$. This contradicts \eqref{eq:disc-sos}, and $\CP_4(\Lor_2)$ is not a spectrahedral shadow. \qed

\begin{remark}\label{rem:disc-context}
For $n\le3$ the cone $\CP_n(\Lor_2)$ is a spectrahedron (\cref{prop:lorentz-two,prop:cubic-positive}), and for $n\ge6$ the statement of \cref{prop:disc} follows from \cite[Cor.~4.24]{Scheiderer}. The new cases are $n=4,5$. The zero set in the disc of a nonzero polynomial that is nonnegative on the disc has dimension at most one, and the cone generated by the powers of the points of a curve is a spectrahedral shadow \cite{ScheidererCurves}. So no face of $\CP_n(\Lor_2)$ of the form of \cref{lem:heredity}\ref{her:face} can be an obstruction, which is why the proof works with the whole cone near a boundary point.
\end{remark}}
\llm{%
\section{Cubics on the ball of dimension four}\label{app:fourball}

This appendix proves the third obstruction of \cref{thm:three}. The base of $\Lor_4$ is the ball $B^4$, with boundary the sphere $S^3$.

\begin{proposition}\label{prop:four}
The cone $\CP_3(\Lor_4)$ is not a spectrahedral shadow, and neither is its face generated by the cubes $v^{\otimes3}$ of the vectors $v$ in the boundary of $\Lor_4$. Consequently $\CP_n(\Lor_d)$ is not a spectrahedral shadow for $d\ge4$ and $n\ge3$, and the cone of the polynomials of degree at most $3$ that are nonnegative on the sphere $S^3$ is not a spectrahedral shadow.
\end{proposition}
\begin{proof}
\emph{The face.} We use the null coordinates \eqref{eq:null-coordinates}: $\Lor_4=\{(a,\mathbf x,b):\ a,b\ge0,\ ab\ge\lVert\mathbf x\rVert^2\}$ with $\mathbf x=(x,y,z)\in\R^3$. The cubic form $(a+b)(ab-\lVert\mathbf x\rVert^2)$ is nonnegative on $\Lor_4$ and vanishes exactly on its boundary. By \cref{lem:heredity}\ref{her:face} it exposes the face
\[
 \mathcal F=\cone\bigl\{v^{\otimes3}:\ v\in\partial\Lor_4\bigr\}
\]
of $\CP_3(\Lor_4)$, and by \cref{cor:monotone}\ref{mon:face} it suffices to show that $\mathcal F$ is not a spectrahedral shadow. In the chart $a=1$ the generators of $\mathcal F$ are
\[
 \phi(\mathbf x)=\bigl(1,\,\mathbf x,\,\lVert\mathbf x\rVert^2\bigr)^{\otimes3},\qquad\mathbf x\in\R^3 .
\]
The only other generator is the cube of $(0,0,1)$, which is the limit of $\rho^{-6}\phi(\rho e_1)$ for $\rho\to\infty$. Let $\mathcal A$ be the span of the entries of $\phi$, that is, of the products of three of the functions $1,x,y,z,\lVert\mathbf x\rVert^2$. Every $p\in\mathcal A$ that is nonnegative on $\R^3$ is $\ell\circ\phi$ for a functional $\ell$ that is nonnegative on $\mathcal F$, by the limit just mentioned.

\emph{Sums of squares.} Suppose that $\mathcal F$ is a spectrahedral shadow. \Cref{lem:lift} gives a space $U$ of finite dimension of semialgebraic functions on $\R^3$ such that every nonnegative $p\in\mathcal A$ is a sum of squares of elements of $U$. Choose a point $\mathbf x_0$ near which the elements of $U$ are analytic. The space $\mathcal A$ is invariant under the substitutions $\mathbf x\mapsto(\mathbf x-\mathbf x_0)/\epsilon$, because they map each of the functions $1,x,y,z,\lVert\mathbf x\rVert^2$ to a linear combination of these functions. So for a nonnegative $p\in\mathcal A$ and every $\epsilon>0$ there are $h_{j,\epsilon}\in U$ with $p\bigl((\mathbf x-\mathbf x_0)/\epsilon\bigr)=\sum_jh_{j,\epsilon}(\mathbf x)^2$, that is,
\[
 p(\mathbf v)=\sum_jh_{j,\epsilon}(\mathbf x_0+\epsilon\mathbf v)^2\qquad(\mathbf v\in\R^3).
\]
By \cref{lem:scale}, with $I$ a point and all weights equal to $1$, every nonnegative $p\in\mathcal A$ is a sum of squares of polynomials.

\emph{A witness.} The cubic form $b\,(x^2+y^2)+a\,(y^2+z^2)-2\sqrt{10}\,xyz$ restricts in the chart to
\begin{equation}\label{eq:witness}
 p=(x^2+y^2+z^2)(x^2+y^2)+y^2+z^2-2\sqrt{10}\,xyz\ \in\mathcal A .
\end{equation}
This polynomial is nonnegative. Let $A=x^2+y^2+z^2$, $B=x^2+y^2$ and $C=y^2+z^2$, so that $p=AB+C-2\sqrt{10}\,xyz$ and $AB+C\ge2\sqrt{ABC}$. It suffices to show $ABC\ge10\,x^2y^2z^2$. This is clear if $xz=0$. Otherwise let $\sigma=y^2/\lvert xz\rvert$. Then $A\ge\lvert xz\rvert\,(2+\sigma)$ and $BC\ge(\lvert xz\rvert+y^2)^2=\lvert xz\rvert^2(1+\sigma)^2$, and therefore
\[
 ABC-10\,x^2y^2z^2\ \ge\ \lvert xz\rvert^3\bigl((2+\sigma)(1+\sigma)^2-10\sigma\bigr)=\lvert xz\rvert^3\bigl(\sigma^3+4\sigma^2-5\sigma+2\bigr)\ \ge\ 0,
\]
because $4\sigma^2-5\sigma+2>0$ for all $\sigma$.

\emph{The witness is not a sum of squares.} Suppose that $p=\sum_jq_j^2$ with polynomials $q_j$, and write this as $p=\lVert\mathbf q\rVert^2$ for a polynomial $\mathbf q$ with vector coefficients. The entries of $\mathbf q$ have degree at most $2$ and no constant term. Since $p$ has no terms $x^2$ and $z^4$, the coefficients of $x$ and of $z^2$ in $\mathbf q$ vanish. Hence
\[
 \mathbf q=\mathbf a\,x^2+\mathbf b\,y^2+\mathbf c\,xy+\mathbf d\,xz+\mathbf e\,yz+\mathbf f\,y+\mathbf g\,z .
\]
Comparing the coefficients of $x^4$, $y^4$, $x^2z^2$, $y^2$ and $z^2$ gives $\lVert\mathbf a\rVert=\lVert\mathbf b\rVert=\lVert\mathbf d\rVert=\lVert\mathbf f\rVert=\lVert\mathbf g\rVert=1$. The coefficient of $x^2y^2$ gives $\lVert\mathbf c\rVert^2=2-2\langle\mathbf a,\mathbf b\rangle\le4$. The coefficient of $xyz$ is $2\langle\mathbf c,\mathbf g\rangle+2\langle\mathbf d,\mathbf f\rangle$, of absolute value at most $2\cdot2+2=6<2\sqrt{10}$. This contradicts \eqref{eq:witness}.

\emph{Consequences.} For $d\ge4$ and $n\ge3$ use \cref{cor:monotone}\ref{mon:order} and \ref{mon:section}. The base of $\mathcal F$ is the set of the moments of order at most $3$ of the probability measures on $S^3$, and the dual of $\mathcal F$ in its span is the cone of the restrictions to $S^3$ of the polynomials of degree at most $3$ that are nonnegative on $S^3$; apply \ref{S:dual} and \ref{S:base}.
\end{proof}

\begin{remark}\label{rem:netzer}
The restriction to $S^3$ of a polynomial of degree at most $3$ has an even and an odd part. Netzer \cite[Rem.~3.10]{NetzerCubics} shows that the set of the cubic forms $q$ on $\R^4$ with $\lvert q\rvert\le1$ on $S^3$ is a spectrahedral shadow. This set is an affine section of the cone of \cref{prop:four}, so the two statements are compatible. For $d\ge5$ the argument of \cite[Thm.~2.5]{NetzerCubics} gives a second proof that $\CP_3(\Lor_d)$ is not a spectrahedral shadow: identify $\Lor_5$ with the cone $\{X:\Tr X\ge0,\ (\Tr X)^2\ge\Tr X^2\}$ of real symmetric $3\times3$ matrices. The cubic $\det(\Tr(X)I-X)$ is nonnegative on it and vanishes exactly on the matrices $xx^\top$. The face that it exposes is the cone generated by the powers $x^{\otimes6}$, $x\in\R^3$, whose dual is the cone of the nonnegative ternary sextics, and this cone is not a spectrahedral shadow \cite[Cor.~4.25]{Scheiderer}.
\end{remark}}
\llm{%
\section{The cases with a semidefinite lift: polyhedral and Lorentz cones}\label{app:positive}

This appendix contains the positive entries of \cref{tab:families}, with explicit linear matrix inequalities, and completes the proof of parts \ref{fam:poly} and \ref{fam:lorentz} of \cref{thm:families}.

For $X\in\Sym^2(\R^q)$ we write $X\succeq0$ if the symmetric matrix $(X_{ij})$ is positive semidefinite; every element of $\CP_2(\cC)$ has this property, because $v\otimes v$ is the matrix $vv^\top$. For $T\in\Sym^3(\R^q)$ we write $T^{(j)}=(T_{abj})_{a,b}$ for the symmetric matrix obtained by fixing the last index.

\subsection{Cones of dimension two}
\begin{proposition}\label{prop:two-dim}
If $\cC$ is a proper cone of dimension $D\le2$, then $\CP_n(\cC)$ is a spectrahedron for every $n\ge1$.
\end{proposition}
\begin{proof}
For $D=1$ the cone $\CP_n(\cC)$ is a ray. For $D=2$ the cone $\cC$ is generated by two rays, and in suitable coordinates its base is $\{1\}\times[0,1]$. A tensor $T\in\Sym^n(\R^2)$ is determined by the numbers $s_0,\dots,s_n$, where $s_k$ is the entry of $T$ with $k$ indices equal to $2$; for $T=(1,x)^{\otimes n}$ we have $s_k=x^k$. So $\CP_n(\cC)$ is the cone of the sequences of moments $s_k=\int x^k\,d\mu$ of the positive measures on $[0,1]$. With the Hankel matrices $H^{(j)}_r=(s_{a+b+j})_{a,b=0}^r$, the solution of the truncated Hausdorff moment problem \cite{Akhiezer}, see also \cite{Dicke}, gives
\[
\begin{array}{lll}
 n=2r: & H^{(0)}_r\succeq0, & H^{(1)}_{r-1}-H^{(2)}_{r-1}\succeq0,\\[3pt]
 n=2r+1: & H^{(1)}_r\succeq0, & H^{(0)}_r-H^{(1)}_r\succeq0 .
\end{array}
\]
These are linear matrix inequalities in $T$.
\end{proof}

\subsection{Orthants and polyhedral cones}
\begin{proposition}[\cite{diananda1962non,hall1963copositive,maxfield1962matrix}]\label{prop:dnn}
For $d\le4$,
\[
 \CP_2(\R^d_+)=\bigl\{X\in\Sym^2(\R^d):\ X\succeq0,\ X_{ij}\ge0\text{ for all }i,j\bigr\}.
\]
\end{proposition}

This is the theorem that a matrix of size at most $4$ is completely positive if and only if it is positive semidefinite with nonnegative entries.

\begin{proposition}[Polyhedral cones]\label{prop:poly}
Let $\cC$ be a proper polyhedral cone of dimension $D\ge3$ and let $n\ge2$. Then $\CP_n(\cC)$ is a spectrahedral shadow if and only if $n=2$ and $D\le4$.
\end{proposition}
\begin{proof}
\emph{The case $n\ge3$.} A base of $\cC$ is a polytope of dimension at least two, so its boundary contains a segment. By \cref{thm:bounds}\ref{bd:strict} and \cref{cor:monotone}\ref{mon:order}, $\CP_n(\cC)$ is not a spectrahedral shadow.

\emph{The case $n=2$, $D\ge5$.} We transfer the obstruction from the orthant. Choose a flag of faces
\[
 \{0\}=F_0\subset F_1\subset\dots\subset F_D=\cC,\qquad\dim F_i=i .
\]
Every face of a polyhedral cone is exposed, so there are $\ell_i\in\cC^\circ$ with $\cC\cap\ker\ell_i=F_{i-1}$. Choose $v_i\in F_i\setminus F_{i-1}$ with $\ell_i(v_i)=1$. For $\epsilon>0$ let
\[
 P_\epsilon e_j=\epsilon^jv_j,\qquad Q_\epsilon v=\bigl(\epsilon^{-i}\ell_i(v)\bigr)_{i=1}^D .
\]
Then $P_\epsilon\R^D_+\subseteq\cC$ and $Q_\epsilon\cC\subseteq\R^D_+$. The entry $(i,j)$ of $Q_\epsilon P_\epsilon$ is $\epsilon^{j-i}\ell_i(v_j)$. It vanishes for $i>j$, because $v_j\in F_j\subseteq F_{i-1}$, it is $1$ for $i=j$, and it tends to $0$ for $i<j$. So $Q_\epsilon P_\epsilon\to\mathrm{id}$ as $\epsilon\to0$. By \cref{cor:approx}, if $\CP_2(\cC)$ were a spectrahedral shadow, then so would be $\CP_2(\R^D_+)$. For $D\ge5$ this contradicts the theorem of \cite{BKT} that the cone $\COP_2(\R^D_+)$ of the copositive matrices is not a spectrahedral shadow, together with \ref{S:dual}.

\emph{The case $n=2$, $D\le4$.} Triangulate a base of $\cC$ into finitely many simplices. The cones $\cC_i$ over the simplices of dimension $D-1$ are simplicial and cover $\cC$, so that
\[
 \CP_2(\cC)=\sum_i\CP_2(\cC_i).
\]
Each summand is linearly isomorphic to $\CP_2(\R^D_+)$, which is a spectrahedron by \cref{prop:dnn}, and a finite sum of spectrahedral shadows is a spectrahedral shadow by \ref{S:image}.
\end{proof}

For example, the cone over a cube of dimension $k$ has dimension $k+1$, so its second power is a spectrahedral shadow exactly for $k\le3$. The threshold does not depend on the number of extreme rays.

\begin{proof}[Proof of \cref{thm:families}\ref{fam:poly}]
For $D\le2$ this is \cref{prop:two-dim}, and for $D\ge3$ it is \cref{prop:poly}. An orthant $\R^d_+$ with $d\le2$, or with $d\le4$ and $n=2$, gives a spectrahedron by \cref{prop:two-dim,prop:dnn}. The statement for the dual cones follows from \ref{S:dual}.
\end{proof}

\subsection{Lorentz cones: second powers}
Let $J=\diag(1,-1,\dots,-1)$ be the matrix of the Lorentz form on $\R^{d+1}$, so that $\Lor_d=\{v=(t,x):\ t\ge0,\ v^\top Jv\ge0\}$.

\begin{proposition}\label{prop:lorentz-two}
For every $d\ge1$,
\[
 \CP_2(\Lor_d)=\bigl\{X\in\Sym^2(\R^{d+1}):\ X\succeq0,\ \Tr(JX)\ge0\bigr\}.
\]
\end{proposition}
\begin{proof}
Let $q(v)=v^\top Qv$ be a quadratic form that is nonnegative on $\Lor_d$. Since $q$ is even, it is nonnegative on $\Lor_d\cup(-\Lor_d)=\{v:\ v^\top Jv\ge0\}$. The form $v^\top Jv$ is positive at $e_0$, so by the S-lemma \cite{SturmZhang} there is $\lambda\ge0$ with $Q-\lambda J\succeq0$. Hence $\COP_2(\Lor_d)=\{R+\lambda J:\ R\succeq0,\ \lambda\ge0\}$, and the claim follows from \eqref{eq:dual}.
\end{proof}

\subsection{Lorentz cones: third powers}
For $v=(t,x)\in\R^4$ let
\[
 X(v)=t\,I_2+x\cdot\sigma=\begin{pmatrix}t+x_3&x_1-ix_2\\x_1+ix_2&t-x_3\end{pmatrix}=\sum_{j=0}^3v_j\sigma_j,
\]
where $\sigma_0=I_2$ and $\sigma_1,\sigma_2,\sigma_3$ are the Pauli matrices. Then $\det X(v)=t^2-\lVert x\rVert^2$, and $v\mapsto X(v)$ is a linear isomorphism of $\Lor_3$ onto the cone $\MSp_2$. The following description is proved in \cite{ZAG}. We include the derivation from Hildebrand's theorem, because the sharpness of \cref{thm:bounds} rests on it.

\begin{proposition}\label{prop:cubic-positive}
For $T\in\Sym^3(\R^4)$,
\begin{equation}\label{eq:pauli}
 T\in\CP_3(\Lor_3)\quad\Longleftrightarrow\quad\sum_{j=0}^3T^{(j)}\otimes\sigma_j\succeq0 .
\end{equation}
In particular $\CP_3(\Lor_3)$ is a spectrahedron, and so is $\CP_3(\Lor_d)$ for $d\le3$.
\end{proposition}
\begin{proof}
For $T=v^{\otimes3}$ the matrix in \eqref{eq:pauli} is $vv^\top\otimes X(v)$, which is positive semidefinite for $v\in\Lor_3$. This proves the implication from left to right.

For a real linear map $h:\R^4\to\C^2$ consider the cubic form
\begin{equation}\label{eq:linear-square}
 f_h(v)=h(v)^*X(v)\,h(v).
\end{equation}
It is nonnegative on $\Lor_3$. Writing $h(v)=\sum_av_ah_a$ with $h_a\in\C^2$, the pairing of $f_h$ with a tensor $T$ is $\sum_{a,b,j}T_{abj}\,h_a^*\sigma_jh_b$, which is the quadratic form of the matrix in \eqref{eq:pauli} at the vector $(h_a)_a\in\C^4\otimes\C^2$. So $T$ satisfies the matrix inequality if and only if $f_h(T)\ge0$ for all $h$. By \eqref{eq:dual} it therefore suffices to show that every cubic form that is nonnegative on $\Lor_3$ lies in the closure of the cone $\Sigma$ generated by the forms $f_h$.

The cone $\Sigma$ is invariant under the linear maps of $\R^4$ that are induced by the congruences $X\mapsto GXG^*$ with $G$ invertible, because the factor $G^*$ can be absorbed into $h$. These maps act transitively on the interior of $\Lor_3$.

\emph{Reduction to a zero at the centre.} Let $f$ be a cubic form that is nonnegative on $\Lor_3$. Adding $\delta t^3$ and letting $\delta\to0$, we may assume that $f$ is positive on the base $t=1$, $\lVert x\rVert\le1$. The ratio $f(1,x)/(1-\lVert x\rVert^2)$ tends to infinity at the boundary of the ball, so it attains its minimum $\lambda>0$ at an interior point. The form $f-\lambda\,t\det X(v)$ is then nonnegative on $\Lor_3$ and has a zero in the interior. The subtracted form lies in $\Sigma$, because the adjugate $\adj X(v)$ is linear in $v$ for matrices of size two and
\[
 \Tr\bigl((\adj X)^*X\,\adj X\bigr)=2\,t\det X .
\]
After a congruence, the interior zero is the point $e_0=(1,0)$, which corresponds to $X=I_2$. A nonnegative function vanishes to second order at an interior zero, so in these coordinates the form is $t\,q_2(x)+q_3(x)$ with $q_i$ homogeneous of degree $i$. It remains to show that such a form $g$, nonnegative on $\Lor_3$, lies in $\Sigma$.

\emph{From the sphere to the ball.} On the boundary of $\Lor_3$ we have $X(v)=zz^*$ with $z\in\C^2$. By \cite[Cor.~3.4]{HildebrandCubics}, the pullback under $z\mapsto zz^*$ of a cubic form that is nonnegative on $\partial\Lor_3$ is a sum of squared absolute values of polynomials in $z$ and $\bar z$ of bidegree $(3,0)$ and $(2,1)$. A polynomial of bidegree $(3,0)$ is a product of three linear forms in $z$, and conjugating one of the factors does not change its absolute value, so bidegree $(2,1)$ suffices. Every polynomial of bidegree $(2,1)$ is $h(v)^*z$ for a real linear map $h$, because its monomials are products of an entry $z_i\bar z_j$ of $X(v)$ and a coordinate of $z$. Since $\lvert h(v)^*z\rvert^2=h(v)^*zz^*h(v)=f_h(v)$, we obtain maps $h_k$ with $g=\sum_kf_{h_k}$ on $\partial\Lor_3$.

We may take the maps $h_k$ independent of $t$. Indeed, on the boundary $X(v)z=\lVert z\rVert^2z=2tz$, so $(x\cdot\sigma)z=tz$. If $h(v)=t\,\beta+H(x)$, then $h(v)^*z=\bigl(H(x)+(x\cdot\sigma)\beta\bigr)^*z$, and we replace $h$ by $H(x)+(x\cdot\sigma)\beta$. For such maps, $f_{h_k}(v)=t\,\lVert h_k(x)\rVert^2+h_k(x)^*(x\cdot\sigma)h_k(x)$. The difference $g-\sum_kf_{h_k}$ is therefore of the form $t\,r_2(x)+r_3(x)$, and it vanishes for $t=1$, $\lVert x\rVert=1$. Taking the even and the odd part in $x$ shows that $r_2$ and $r_3$ vanish on the sphere, and hence identically. So $g=\sum_kf_{h_k}\in\Sigma$.

\emph{Smaller $d$.} For $d<3$ the cone $\Lor_d$ is the section of $\Lor_3$ by a coordinate subspace, and \cref{cor:monotone}\ref{mon:section} applies. Explicitly, for $T\in\Sym^3(\R^{d+1})$ the condition is $\sum_{j=0}^dT^{(j)}\otimes\sigma_j\succeq0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:families}\ref{fam:lorentz}]
The positive cases are \cref{prop:two-dim} for $d=1$, where $\Lor_1\cong\R^2_+$, \cref{prop:lorentz-two} for $n=2$, and \cref{prop:cubic-positive} for $n=3$, $d\le3$. In all other cases $n\ge4$ and $d\ge2$, or $n=3$ and $d\ge4$. Since $\dim\Lor_d=d+1$, these are excluded by \cref{thm:bounds}\ref{bd:quartic} and \ref{bd:cubic}, or directly by \cref{prop:disc,prop:four}. The statement for the dual cones follows from \ref{S:dual}.
\end{proof}}
\llm{%
\section{Positive semidefinite matrices and powers of pure states}\label{app:psd}

This appendix proves parts \ref{fam:psd} and \ref{fam:bose} of \cref{thm:families} and \cref{cor:symmetric}. All negative statements for the matrix cones follow from one obstruction, for the cone generated by the squares $X\otimes X$ of the positive semidefinite real symmetric $3\times3$ matrices.

\subsection{Real symmetric matrices of size three}
The face of $\CP_2(\SSp_3)$ generated by the squares of the matrices of rank one is the cone generated by the tensors $x^{\otimes4}$, $x\in\R^3$. Its dual is the cone of the nonnegative ternary quartics, which are sums of squares by Hilbert's theorem \cite{Hilbert}, so this face is a spectrahedron and gives no obstruction. We use a face that also contains squares of matrices of rank two.

\begin{proposition}\label{prop:real}
The cone $\CP_2(\SSp_3)$ is not a spectrahedral shadow. Consequently $\CP_n(\SSp_d)$ and $\CP_n(\MSp_d)$ are not spectrahedral shadows for $d\ge3$ and $n\ge2$.
\end{proposition}
\begin{proof}
\emph{The face.} For $X=(X_{ij})\in\SSp_3$ the quadratic form
\[
 c(X)=(X_{11}-X_{22})^2+X_{11}X_{33}-X_{13}^2
\]
is nonnegative, and it vanishes if and only if $X_{11}=X_{22}$ and $X_{11}X_{33}=X_{13}^2$. We determine these matrices. If $X_{11}=0$, then $X_{22}=0$ and $X$ is a multiple of $E_{33}$. If $X_{11}>0$, normalise $X_{11}=1$ and write $x=X_{12}$, $y=X_{13}$. Then $X_{22}=1$ and $X_{33}=y^2$. The Schur complement of the entry $X_{11}$ is $\begin{psmallmatrix}1-x^2&X_{23}-xy\\X_{23}-xy&0\end{psmallmatrix}$, and it is positive semidefinite if and only if $\lvert x\rvert\le1$ and $X_{23}=xy$. So the zeros with $X_{11}=1$ are the matrices
\[
 X(x,y)=\begin{pmatrix}1&x&y\\x&1&xy\\y&xy&y^2\end{pmatrix},\qquad-1\le x\le1,\quad y\in\R .
\]
By \cref{lem:heredity}\ref{her:face}, the face $\mathcal F=\CP_2(\SSp_3)\cap\ker c$ is generated by the tensors $X(x,y)^{\otimes2}$ and by $E_{33}^{\otimes2}=\lim_{y\to\infty}y^{-4}X(0,y)^{\otimes2}$. By \cref{cor:monotone}\ref{mon:face} it suffices to show that $\mathcal F$ is not a spectrahedral shadow.

The entries of $X(x,y)^{\otimes2}$ span the space
\[
 \mathcal A=\spn\bigl\{fg:\ f,g\in\{1,\,x,\,y,\,xy,\,y^2\}\bigr\}.
\]
Every $p\in\mathcal A$ that is nonnegative on the strip $[-1,1]\times\R$ is the composition of $(x,y)\mapsto X(x,y)^{\otimes2}$ with a functional that is nonnegative on $\mathcal F$, by the limit above. The space $\mathcal A$ is invariant under the affine substitutions $y\mapsto\alpha y+\beta$.

\emph{Sums of squares.} Suppose that $\mathcal F$ is a spectrahedral shadow. \Cref{lem:lift} gives a space $U$ of finite dimension of semialgebraic functions on the strip. Choose an open interval $I\subset(-1,1)$ and $y_0\in\R$ such that the elements of $U$ are analytic near $I\times\{y_0\}$. For a nonnegative $p\in\mathcal A$ and $\epsilon>0$, apply the lift to $p(x,(y-y_0)/\epsilon)$ and evaluate at $(x,y_0+\epsilon y)$:
\[
 p(x,y)=\sum_jh_{j,\epsilon}(x,\,y_0+\epsilon y)^2 .
\]
Here $x$ is not rescaled. By \cref{lem:scale}, with $a=x$ and $z=y$, and after shrinking $I$, there is a space $\mathcal W$ of finite dimension of analytic functions on $I$, which does not depend on $p$, such that every nonnegative $p\in\mathcal A$ is, for $x\in I$, a sum of a bounded number of squares of polynomials in $y$ with coefficients in $\mathcal W$. The lemma gives this identity for $y$ in an open set, and it extends to all $y$ because both sides are polynomials in $y$.

\emph{A family of witnesses.} For $c>2$ and $t>0$ let
\[
 p_{c,t}(x,y)=y^2(y+x-c)^2+t\,y+t^2 .
\]
It lies in $\mathcal A$, because $y(y+x-c)=y^2+xy-cy$. It is nonnegative on the strip: for $y\ge0$ all terms are nonnegative, and for $y<0$ we have $\lvert y+x-c\rvert>1$, so that $p_{c,t}\ge y^2+ty+t^2$.

Fix $c$. In a representation of $p_{c,t}$ as above, the summands have degree at most $2$ in $y$. In vector notation,
\[
 p_{c,t}=\bigl\lVert A_t(x)\,y^2+B_t(x)\,y+C_t(x)\bigr\rVert^2,
\]
with the entries of $A_t,B_t,C_t$ in $\mathcal W$. Comparing the coefficients of $y^4$, $y^0$ and $y^1$ gives, for all $x\in I$,
\[
 \lVert A_t\rVert=1,\qquad\lVert C_t\rVert=t,\qquad2\langle B_t,C_t\rangle=t .
\]
The value at $y=1$ shows that $B_t$ is bounded for $t\to0$. A function in $\mathcal W$ is determined by its values at finitely many points of $I$, so along a sequence $t\to0$ we have $A_t\to A$, $B_t\to B$ and $C_t/t\to H$, with entries in $\mathcal W$. In the limit, $y^2(y+x-c)^2=\lVert Ay^2+By\rVert^2$, so $Ay+B$ vanishes at $y=c-x$, that is, $B=(x-c)A$. The identity $2\langle B_t,C_t/t\rangle=1$ then gives
\[
 \frac1{x-c}=2\,\langle A(x),H(x)\rangle\ \in\ \spn\{fg:\ f,g\in\mathcal W\}\qquad(x\in I).
\]
The space on the right has finite dimension and does not depend on $c$. But the functions $x\mapsto1/(x-c)$, $c>2$, are linearly independent on $I$: a linear relation between finitely many of them, multiplied by the denominators and evaluated at one of the poles, shows that the corresponding coefficient vanishes. This is a contradiction.

\emph{Consequences.} For $d\ge3$, the matrices in $\SSp_d$ or in $\MSp_d$ that are real symmetric and supported on the first three coordinates form a linear section isomorphic to $\SSp_3$. Apply \cref{cor:monotone}\ref{mon:order} and \ref{mon:section}.
\end{proof}

So the cone generated by the products $\rho\otimes\rho$ of the positive semidefinite $3\times3$ matrices, real or complex, is not a spectrahedral shadow, and neither is the cone of the quadratic forms that are nonnegative on these matrices.

\begin{proof}[Proof of \cref{thm:families}\ref{fam:psd}]
For $d=1$ the cones are rays. For $d=2$, the map $v\mapsto X(v)$ of \cref{app:positive} identifies $\MSp_2$ with $\Lor_3$, and its restriction to $x_2=0$ identifies $\SSp_2$ with $\Lor_2$, so the claim is \cref{thm:families}\ref{fam:lorentz}. For $d\ge3$ it is \cref{prop:real}.
\end{proof}

\begin{proof}[Proof of \cref{cor:symmetric}]
The irreducible symmetric cones are the cones of squares of the simple Euclidean Jordan algebras. Those of rank $1$ and $2$ are the ray and the Lorentz cones $\Lor_d$, $d\ge2$, for which $\CP_2$ is a spectrahedron (\cref{prop:lorentz-two}). Those of rank at least $3$ are the cones of the positive semidefinite Hermitian matrices of size $d\ge3$ over the real numbers, the complex numbers and the quaternions, and the cone of squares of the Albert algebra of Hermitian $3\times3$ matrices over the octonions. In each of these algebras the real symmetric $3\times3$ matrices, embedded in a diagonal block, form a Jordan subalgebra, and the cone of squares of a Jordan subalgebra is the intersection of the subalgebra with the cone of squares of the algebra. So $\SSp_3$ is a linear section of each of these cones, and \cref{prop:real} with \cref{cor:monotone}\ref{mon:section} shows that $\CP_2$ is not a spectrahedral shadow. The statement for $\COP_2$ follows from \ref{S:dual}.
\end{proof}

\subsection{Powers of pure states}
The space $\Sym^n(\Herm_d)$ consists of the Hermitian operators on $(\C^d)^{\otimes n}$ that commute with the permutations of the $n$ factors, and $\CP_n(\MSp_d)$ is the cone generated by the operators $\rho^{\otimes n}$ with $\rho\succeq0$. For $d,n\ge2$ let
\[
 \Bose_{d,n}=\cone\bigl\{(\psi\psi^*)^{\otimes n}:\ \psi\in\C^d\bigr\}.
\]
Its elements of trace $1$ are the separable states of $n$ systems of dimension $d$ that are supported on the symmetric subspace $\Sym^n(\C^d)$; every such state is a mixture of powers of pure states. Part \ref{fam:bose} of \cref{thm:families} is the following theorem.

\begin{theorem}[Separable states on the symmetric subspace]\label{thm:bose}
The cones $\Bose_{2,2}$ and $\Bose_{2,3}$ are spectrahedra. In all other cases, that is, for $d=2$ and $n\ge4$ and for $d\ge3$ and $n\ge2$, the cone $\Bose_{d,n}$ is not a spectrahedral shadow.
\end{theorem}
\begin{proof}
\emph{A face of $\CP_n(\MSp_d)$.} For a positive semidefinite matrix $X$ with eigenvalues $\lambda_i$ we have $(\Tr X)^2-\Tr X^2=2\sum_{i<j}\lambda_i\lambda_j\ge0$, with equality if and only if $X$ has rank at most one. The form $c_n(X)=(\Tr X)^{n-2}\bigl((\Tr X)^2-\Tr X^2\bigr)$ of degree $n$ is therefore nonnegative on $\MSp_d$, and its zeros are the matrices $\psi\psi^*$. By \cref{lem:heredity}\ref{her:face},
\begin{equation}\label{eq:bose-face}
 \Bose_{d,n}=\CP_n(\MSp_d)\cap\ker c_n .
\end{equation}
For $d=2$ and $n\in\{2,3\}$ the cone $\CP_n(\MSp_2)$ is a spectrahedron by \cref{thm:families}\ref{fam:psd}, hence so is $\Bose_{2,n}$.

\emph{Four qubits.} Identify $\MSp_2$ with $\Lor_3$. The matrices $\psi\psi^*$ are the points of the boundary of $\Lor_3$, so $\Bose_{2,4}$ is the face of $\CP_4(\Lor_3)$ generated by the powers of the boundary points. The projection $\pi(t,x_1,x_2,x_3)=(t,x_1,x_2)$ maps the boundary of $\Lor_3$ onto $\Lor_2$. Hence $\pi^{\otimes4}(\Bose_{2,4})=\CP_4(\Lor_2)$. By \cref{prop:disc} and \ref{S:image}, $\Bose_{2,4}$ is not a spectrahedral shadow.

\emph{More qubits.} The partial trace over $n-k$ factors maps $(\psi\psi^*)^{\otimes n}$ to $\lVert\psi\rVert^{2(n-k)}(\psi\psi^*)^{\otimes k}$, so $\Bose_{d,k}$ is a linear image of $\Bose_{d,n}$ for $k\le n$. Hence $\Bose_{2,n}$ is not a spectrahedral shadow for $n\ge4$, and for $d\ge3$ it suffices to treat $\Bose_{d,2}$.

\emph{Two qutrits.} Let $d\ge3$, and let $\Pi$ be the orthogonal projection of $\C^d$ onto the span of $e_4,\dots,e_d$. The functional $T\mapsto\Tr\bigl((\Pi\otimes I)T\bigr)$ is nonnegative on $\Bose_{d,2}$. Its value at $(\psi\psi^*)^{\otimes2}$ is $\lVert\Pi\psi\rVert^2\lVert\psi\rVert^2$, which vanishes if and only if $\psi\in\C^3$. As in \cref{lem:heredity}\ref{her:face}, the intersection of $\Bose_{d,2}$ with the kernel of this functional is $\Bose_{3,2}$. Next let $\Omega=\sum_{i=1}^3e_i\otimes e_i$. The functional $T\mapsto\bra\Omega T\ket\Omega$ is nonnegative on $\Bose_{3,2}$, with the value $\lvert v^\top v\rvert^2$ at $(vv^*)^{\otimes2}$, where $v^\top v=v_1^2+v_2^2+v_3^2$. The vectors $v\in\C^3$ with $v^\top v=0$ are exactly the vectors
\[
 v=\iota(\psi\otimes\psi)=\bigl(\psi_1^2-\psi_2^2,\ i(\psi_1^2+\psi_2^2),\ 2\psi_1\psi_2\bigr),\qquad\psi\in\C^2,
\]
where $\iota:\Sym^2(\C^2)\to\C^3$ is a linear isomorphism: for such $v$ one has $v_1-iv_2=2\psi_1^2$, $v_1+iv_2=-2\psi_2^2$ and $v_3^2=-(v_1-iv_2)(v_1+iv_2)$, and these equations can be solved for $\psi$ whenever $v^\top v=0$. Hence $(vv^*)^{\otimes2}=(\iota\otimes\iota)(\psi\psi^*)^{\otimes4}(\iota\otimes\iota)^*$, and the intersection of $\Bose_{3,2}$ with the kernel of the functional is the image of $\Bose_{2,4}$ under the injective linear map $Y\mapsto(\iota\otimes\iota)Y(\iota\otimes\iota)^*$. Since $\Bose_{2,4}$ is not a spectrahedral shadow, neither are $\Bose_{3,2}$ and $\Bose_{d,2}$.
\end{proof}

\begin{remark}[Quartics on the sphere and an independent certificate]\label{rem:certificate}
Writing $\psi\psi^*=\frac12(I+r\cdot\sigma)$ with $\lVert r\rVert=1$, the dual of $\Bose_{2,4}$ is the cone of the polynomials of degree at most $4$ that are nonnegative on the sphere $S^2$. By \cref{thm:bose} it is not a spectrahedral shadow, whereas for degree $3$ the corresponding cone is a spectrahedron \cite{HildebrandCubics}.

There is a second proof of this fact, which does not use \cref{app:disc}. With $\psi=(1,z)$ the entries of $(\psi\psi^*)^{\otimes4}$ are the monomials $z^j\bar z^k$, $0\le j,k\le4$. By \cite[Thm.~2]{FawziSep}, the closed convex hull of the points $(z^j\bar z^k)_{j,k\le4}$, $z\in\C$, is not a spectrahedral shadow if there is a polynomial $p(z)=\sum_{j,k=0}^4C_{jk}\bar z^jz^k$ that is nonnegative on $\C$ and is not a sum of squares of real polynomials in $\operatorname{Re}z$ and $\operatorname{Im}z$. The real symmetric matrix
\[
 C=\begin{pmatrix}
 5&-92&-68&-833&986\\
 -92&2796&-2195&-501&1321\\
 -68&-2195&-4212&3065&1915\\
 -833&-501&3065&4012&-1\\
 986&1321&1915&-1&1
 \end{pmatrix}
\]
gives such a polynomial. Both properties are certified in exact rational arithmetic by the script \texttt{anc/verify\_certificate.py}, which reads \texttt{anc/certificate.json}: positivity by a positive definite Gram matrix for $(1+\lvert z\rvert^2)\,p$, and the failure to be a sum of squares by a linear functional with a positive definite moment matrix that is negative on $p$.
\end{remark}

\begin{remark}[Bound entanglement]\label{rem:bound}
For $d=2$ and $n\le3$ the cone $\Bose_{2,n}$ is described by the positivity of a partial transpose, by the criterion of Peres and Horodecki in the dimensions $2\times2$ and $2\times3$ \cite{Horodecki}. Tóth and Gühne \cite{TothGuhne} constructed a state on the symmetric subspace of two qutrits that is entangled and has a positive partial transpose. \Cref{thm:bose} shows more: for two qutrits, for four qubits and in all larger cases, no criterion given by a semidefinite program of finite size is exact.
\end{remark}}
\llm{%
\section{Second powers in dimension three}\label{app:planar}

This appendix proves part \ref{low:planar} of \cref{thm:low}. By \cref{sec:conventions} it is a statement about quadratic polynomials on planar convex bodies.

\begin{theorem}\label{thm:planar}
Let $\cC$ be a proper cone of dimension three. Then $\CP_2(\cC)$ is a spectrahedral shadow if and only if $\cC$ is semialgebraic. Equivalently, for a compact convex body $B\subset\R^2$, the cone $\Pol_2(B)$ of the quadratic polynomials that are nonnegative on $B$ is a spectrahedral shadow if and only if $B$ is semialgebraic.
\end{theorem}

If $\CP_2(\cC)$ is a spectrahedral shadow, then $\cC$ is semialgebraic by \cref{cor:monotone}\ref{mon:order}. For the converse we use Scheiderer's theorem that the closed convex hull of a semialgebraic set of dimension at most one is a spectrahedral shadow \cite[Thm.~6.1]{ScheidererCurves}.

\subsection{Setting}
Let $B\subset\R^2$ be a compact convex semialgebraic body, let $\cC_B=\cone(\{1\}\times B)\subset\R^3$, and let
\[
 P(B)=\{q\in\R[x,y]_{\le2}:\ q\ge0\text{ on }B\},\qquad
 P_\partial(B)=\{q\in\R[x,y]_{\le2}:\ q\ge0\text{ on }\partial B\}.
\]
Let $A(B)$ be the cone of the affine functions that are nonnegative on $B$. For a quadratic polynomial $q$ we write $Q$ for the quadratic form on $\R^3$ with $Q(1,x,y)=q(x,y)$, and also for its symmetric matrix. The \emph{signature} of $q$ is the pair of the numbers of the positive and of the negative eigenvalues of $Q$.

The cone $P_\partial(B)$ is a spectrahedral shadow: apply the theorem on curves to the image of $\partial B$ under $(x,y)\mapsto(x,y,x^2,xy,y^2)$, pass to the cone over its convex hull by \ref{S:base}, and dualise by \ref{S:dual}. In the same way $A(B)$ is a spectrahedral shadow. For $w\in\R^3$ let
\[
 P_w(B)=\{q\in P_\partial(B):\ Q(w)\le0\},
\]
which is again a spectrahedral shadow.

\begin{lemma}\label{lem:concave}
If $w\notin\cC_B\cup(-\cC_B)$, then $P_w(B)\subseteq P(B)$. This holds in particular for the directions $w=(0,d)$ with $d\in\R^2\setminus\{0\}$.
\end{lemma}
\begin{proof}
Let $q\in P_w(B)$ and let $v$ be an interior point of $\cC_B$. Since neither $w$ nor $-w$ lies in $\cC_B$, the line $v+\R w$ meets $\cC_B$ in a bounded segment. Its endpoints lie on the boundary of $\cC_B$, where $Q\ge0$ because $q\ge0$ on $\partial B$. The function $\tau\mapsto Q(v+\tau w)$ is a quadratic polynomial with leading coefficient $Q(w)\le0$, so it is concave, and it is nonnegative at the endpoints of the segment. Hence $Q(v)\ge0$.
\end{proof}

\subsection{Reduction to a cap}
Partition $\partial B$ into finitely many segments and arcs such that every arc is real analytic with positive curvature in its relative interior. Such a partition exists by semialgebraic cell decomposition, cutting also at the finitely many zeros of the curvature of each analytic piece that is not a segment. After a further subdivision, each arc is a graph in suitable coordinates, and its one-sided tangents at the two endpoints, which exist by convexity, differ from its chord. The convex hull of an arc is called a \emph{cap}; it is bounded by the arc and its chord. The caps and the polygon through the partition points cover $B$, so $P(B)$ is the intersection of the cone $P$ of the polygon and the cones $P$ of the caps. The cone of the polygon is a spectrahedral shadow by \cref{prop:poly} and \ref{S:dual}. By \ref{S:image} it remains to prove that $P(B)$ is a spectrahedral shadow when $B$ is a cap.

From now on $B$ is a cap with arc $\gamma$. A supporting line of $B$ that is not the line of the chord meets $B$ in exactly one point, which lies on $\gamma$.

\subsection{The extreme rays}
The cone $P(B)$ is closed and pointed, so it is generated by its extreme rays. We sort them by signature.

\begin{lemma}\label{lem:low-rank}
Let $B$ be a cap. Every extreme ray of $P(B)$ is generated by a polynomial $q$ of one of the following three kinds:
\begin{enumerate}[label=(\alph*)]
\item\label{ext:psd} $q$ is nonnegative on $\R^2$, that is, $Q\succeq0$;
\item\label{ext:product} $q=\ell\,m$ with $m\in A(B)$ and $\ell$ one of three affine functions that depend only on $B$: the equations of the chord and of the tangents of $\gamma$ at its two endpoints;
\item\label{ext:hyperbolic} $q$ has signature $(1,2)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $q$ generate an extreme ray. If $q$ has a zero in the interior of $B$, then its gradient vanishes there and its Hessian is positive semidefinite, so $q\ge0$ on $\R^2$ by Taylor's formula. This is case \ref{ext:psd}. Assume now that $q>0$ in the interior of $B$ and that $Q$ is not positive semidefinite. Then $Q$ has a negative eigenvalue, and also a positive one, since $q\ne0$ is nonnegative on a set with interior. The signature is $(1,1)$, $(2,1)$ or $(1,2)$.

\emph{Signature $(1,1)$.} Then $q=\ell_1\ell_2$ for affine functions $\ell_1,\ell_2$ that are not proportional. Neither of them vanishes in the interior of $B$, so we may assume $\ell_1,\ell_2\in A(B)$. If $\ell_1=m+m'$ with $m,m'\in A(B)$ not proportional, then $q=m\ell_2+m'\ell_2$ would not be extreme. So $\ell_1$ and $\ell_2$ generate extreme rays of $A(B)$, and each of them vanishes at a point of $\partial B$. At an endpoint of $\gamma$, the affine functions in $A(B)$ that vanish there form the cone generated by the equations of the chord and of the tangent. So if one of the factors vanishes at an endpoint, then, being extreme, it is a multiple of one of these two equations, and we are in case \ref{ext:product}. The same holds if a factor vanishes at a point of the open chord, since it is then the equation of the chord. Otherwise $\ell_1$ and $\ell_2$ are the equations of the tangents at two points $p_1\ne p_2$ of the open arc. By the positive curvature, $\ell_i(x)\ge c\,\lVert x-p_i\rVert^2$ for $x\in B$ near $p_i$, and the other factor is positive at $p_i$. Hence $q\ge c'\lVert x-p_i\rVert^2$ on $B$ near $p_i$, and $q>0$ on the rest of $B$. If $m$ is the equation of the line through $p_1$ and $p_2$, then $q-\epsilon m^2\in P(B)$ for small $\epsilon>0$, and $q=(q-\epsilon m^2)+\epsilon m^2$ is not extreme.

\emph{Signature $(2,1)$.} Write $Q=\lVert M\rVert^2-L^2$ with a linear form $L$ and a linear map $M:\R^3\to\R^2$ such that $(M,L)$ is invertible. Two distinct zeros $z_1,z_2\in\{1\}\times B$ of $Q$ cannot lie on the same side of $L=0$: otherwise, say with $L(z_i)=\lVert M(z_i)\rVert>0$, the triangle inequality at the midpoint would give $Q<0$ there, because $M(z_1)$ and $M(z_2)$ are not positive multiples of each other. So $q$ has at most two zeros in $B$. Let $p$ be one of them, with $z=(1,p)$. The differential of $q$ at $p$ is $d\mapsto2Q(z,(0,d))$. It is not zero because $Q$ is nonsingular and $Q(z,z)=0$, and it is nonnegative on the directions that point into $B$. On its kernel the quadratic part $d\mapsto Q((0,d))$ of $q$ is positive, because $Q$ is positive semidefinite on the orthogonal complement of the null vector $z$, with kernel $\R z$. It follows that $q(x)\ge c\,\lVert x-p\rVert^2$ for $x\in B$ near $p$: a sequence violating this would have a limit direction in the kernel of the differential. Let $m\ne0$ be an affine function that vanishes at the zeros of $q$ in $B$. Then $q-\epsilon m^2\in P(B)$ for small $\epsilon>0$, and $q$ is not extreme. So this signature does not occur.
\end{proof}

The polynomials of kind \ref{ext:psd} form a spectrahedron, and those of kind \ref{ext:product} lie in the three cones $\ell\,A(B)$, which are spectrahedral shadows. For kind \ref{ext:hyperbolic} we show that finitely many of the cones $P_w(B)$ suffice (\cref{prop:finite}). This needs two lemmas on zeros. Multiplicities are orders of vanishing along the arc, in an analytic parameter.

\begin{lemma}\label{lem:rolle}
Let $U$ be a space of dimension $r$ of real analytic semialgebraic functions on an interval $(0,\beta)$. Then there is $\beta'\in(0,\beta]$ such that every nonzero element of $U$ has at most $r-1$ zeros in $(0,\beta')$, counted with multiplicity.
\end{lemma}
\begin{proof}
By induction on $r$. A nonzero $h\in U$ has no zeros near $0$, since its zero set is semialgebraic and contains no interval. On a shorter interval, divide $U$ by $h$ and differentiate. The result is a space of dimension $r-1$ of analytic semialgebraic functions. If $g/h$ has $r$ zeros, then by Rolle's theorem $(g/h)'$ has $r-1$ zeros, counted with multiplicity, or vanishes identically; in the latter case $g$ is a multiple of $h$.
\end{proof}

\begin{lemma}\label{lem:contacts}
Let $B$ be a cap and let $q$ generate an extreme ray of $P(B)$, of signature $(1,2)$. Suppose that $q$ has finitely many zeros in $B$, none of them in the open chord, and that at each zero at an endpoint of $\gamma$ the derivatives of $q$ in the directions of the arc and of the chord are positive. Count each zero at an endpoint once and each zero in the open arc with its multiplicity. Then the total is at least five.
\end{lemma}
\begin{proof}
Suppose that the total is at most four. To vanish at the endpoints in question, and to the same orders as $q$ at the zeros on the open arc, are at most four linear conditions on a quadratic polynomial. The space of the quadratic polynomials has dimension six, so there is a polynomial $p$ that satisfies them and is not a multiple of $q$. We claim that $\lvert p\rvert\le c\,q$ on $B$ for a constant $c$. Then $q\pm p/c\in P(B)$, and $q$ is not extreme.

Away from the zeros of $q$ the claim is clear. At a zero $p_0$ at an endpoint, the two positive derivatives give $q(x)\ge c'\lVert x-p_0\rVert$ on $B$ near $p_0$, and $\lvert p(x)\rvert\le c''\lVert x-p_0\rVert$. At a zero $p_1$ on the open arc, the bound holds along the arc by the orders of vanishing. The derivative of $q$ along the arc vanishes at $p_1$ and the differential of $q$ does not, as in the proof of \cref{lem:low-rank}, so the derivative of $q$ in a fixed direction pointing into $B$ is bounded below by a positive constant near $p_1$. Integrating in this direction from the arc, and using that the derivative of $p$ is bounded, extends the bound from the arc to $B$ near $p_1$.
\end{proof}

\subsection{Finitely many directions}
\begin{proposition}\label{prop:finite}
Let $B$ be a cap. There is a finite set of vectors $w\notin\cC_B\cup(-\cC_B)$ such that every polynomial of signature $(1,2)$ that generates an extreme ray of $P(B)$ lies in one of the cones $P_w(B)$.
\end{proposition}
\begin{proof}
Let $w_1,w_2,w_3$ be the vectors $(0,d)$ with $d$ parallel to the chord and to the two tangents of $\gamma$ at its endpoints, and let $w_4,w_5,\dots$ be dense in the complement of $\cC_B\cup(-\cC_B)$. Suppose that no finite set suffices. Then for every $j$ there is a generator $q_j$ of an extreme ray, of signature $(1,2)$ and with coefficient vector of norm $1$, with $Q_j(w_i)>0$ for all $i\le j$. Along a subsequence $Q_j\to Q$.

\emph{The limit is a square.} By density $Q\ge0$ outside $\cC_B\cup(-\cC_B)$, and $Q\ge0$ on $\pm\cC_B$ because $q_j\in P(B)$. So $Q\succeq0$. Each $Q_j$ has only one positive eigenvalue, hence so does $Q\ne0$, and $Q=L^2$ for a linear form $L\ne0$. Let $\ell$ be the affine function $\ell(x)=L(1,x)$. Write
\[
 Q_j=L_j^2-\lVert M_j\rVert^2,\qquad L_j\to L,\quad M_j\to0,
\]
by the spectral decomposition, with linear maps $M_j:\R^3\to\R^2$.

\emph{Zeros and tangents.} Each $q_j$ has a zero in $B$, since otherwise it would be an interior point of $P(B)$. The zeros lie on $\partial B$, because a polynomial with a zero in the interior of $B$ is of kind \ref{ext:psd}. Let $z=(1,p)$ with $q_j(p)=0$. Then $L_j(z)^2=\lVert M_j(z)\rVert^2\ne0$, and the differential of $q_j$ at $p$ is the restriction to $\{0\}\times\R^2$ of a multiple of
\[
 L_j-\bigl\langle M_j(z)/L_j(z),\,M_j(\,\cdot\,)\bigr\rangle,
\]
where $M_j(z)/L_j(z)$ has norm $1$. As $j\to\infty$ these linear forms converge to $L$, uniformly in the zero. Two consequences: every limit of zeros of the $q_j$ is a zero of $\ell$, and the lines through the zeros $p$ in the kernel of the differential of $q_j$ at $p$ converge to the line $\ell=0$.

Moreover, if $z$ is a null vector of a form $Q_j$ of signature $(1,2)$ and $Q_j(z,w)=0$, then $Q_j(w)\le0$, by the Cauchy--Schwarz inequality in the coordinates $(L_j,M_j)$. Since $Q_j(w_i)>0$ for $i\le3$, the differential of $q_j$ at a zero does not vanish in the directions of the chord and of the two endpoint tangents. Therefore $q_j$ has no zero in the open chord, where the derivative along the chord would vanish, and at a zero at an endpoint of $\gamma$ the derivatives along the arc and along the chord are positive.

The restriction of $\ell^2$ to $\gamma$ is not zero, so for large $j$ the restriction of $q_j$ to $\gamma$ is not zero and, being analytic and semialgebraic, has finitely many zeros. Thus \cref{lem:contacts} applies to $q_j$ for large $j$: counted as there, $q_j$ has at least five zeros. In particular it has zeros on the open arc, where its differential vanishes along the tangent of $\gamma$.

\emph{The zeros coalesce.} Let $p$ be a limit of zeros of the $q_j$ on the open arc. By the above, $\ell(p)=0$ and the line $\ell=0$ is the tangent of $\gamma$ at $p$, one-sided if $p$ is an endpoint. This line is not the line of the chord, so it meets $B$ only at $p$. Since every limit of zeros of the $q_j$ is a zero of $\ell$, all zeros of $q_j$ tend to $p$.

\emph{Case 1: $p$ lies on the open arc.} By the positive curvature, $\ell$ vanishes to order exactly two along $\gamma$ at $p$, and $\ell^2$ to order exactly four. In an analytic parameter of $\gamma$, the fourth derivative of $\ell^2$ is nonzero near $p$, and hence so is that of $q_j$ for large $j$. By Rolle's theorem $q_j$ has at most four zeros near $p$, counted with multiplicity, and for large $j$ these are all its zeros. This contradicts \cref{lem:contacts}.

\emph{Case 2: $p$ is an endpoint of $\gamma$.} Choose coordinates in which $p$ is the origin, the arc near $p$ is the graph $y=g(x)$, $x>0$, with $g(0)=g'(0)=0$ and $g$ positive and strictly convex, and the chord lies on the line $y=kx$ with $k>0$. For small $x>0$ the function $g$ is analytic and semialgebraic. Let
\[
 s=x+\frac{g(x)}x .
\]
This is an increasing analytic function of $x$ with an analytic semialgebraic inverse, because $g(x)/x$ is increasing and tends to $0$. We use $s$ as a parameter of the arc.

The restrictions of the quadratic polynomials to the arc span a space of dimension at most six. By \cref{lem:rolle}, on an interval $0<s<\beta'$ each of them has at most five zeros with multiplicity, or vanishes identically. The zeros of $q_j$ on the open arc have even multiplicity, so their total multiplicity is at most four. By \cref{lem:contacts}, for large $j$ the polynomial $q_j$ vanishes at the origin and has exactly four zeros on the open arc, counted with multiplicity. Write
\[
 q_j(x,y)=a_jx+b_jy+c_jx^2+d_jxy+e_jy^2 .
\]
The positive derivatives at the origin along the arc and along the chord give $a_j>0$ and $a_j+kb_j>0$, and $Q_j(w)>0$ for $w=(0,1,0)$ gives $c_j>0$. Consider
\[
 u_j(s)=\frac{q_j(x,g(x))}x=a_j+b_j\frac{g(x)}x+c_jx+d_j\,g(x)+e_j\frac{g(x)^2}x .
\]
It is nonnegative, it extends continuously to $s=0$ with $u_j(0)=a_j$, and it has four zeros with multiplicity, which tend to $0$. The five functions on the right-hand side span a space that contains $1$ and $s$. Their second derivatives with respect to $s$ therefore span a space of dimension at most three, and by \cref{lem:rolle}, after shrinking $\beta'$ once more, $u_j''$ has at most two zeros with multiplicity or vanishes identically. It does not vanish identically: otherwise $u_j$ would be affine in $s$, and an affine function with a zero of even multiplicity is zero, whereas $u_j(0)=a_j>0$.

Let $s_j$ be the smallest zero of $u_j$. By Rolle's theorem $u_j''$ has at least two zeros, with multiplicity, between the smallest and the largest zero of $u_j$. So it has no zero in $(0,s_j)$. Its sign there is positive: $u_j$ is nonnegative and vanishes at $s_j$ together with its derivative, and a concave function with these properties would be nonpositive on $(0,s_j]$, whereas $u_j(0)=a_j>0$. By convexity, $u_j(s)\le a_j(1-s/s_j)$ on $[0,s_j]$, and therefore
\[
 \limsup_{s\to0}\frac{u_j(s)-a_j}s\le-\frac{a_j}{s_j}.
\]
On the other hand $0\le g(x)/x\le s$, $b_j>-a_j/k$ and $c_j>0$, and the functions $g(x)$ and $g(x)^2/x$ are $o(s)$. Hence
\[
 \liminf_{s\to0}\frac{u_j(s)-a_j}s\ge-\frac{a_j}k .
\]
Together these give $s_j\ge k$ for all large $j$, which contradicts $s_j\to0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:planar}]
Let $B$ be a cap. Consider the sum of the cone of the quadratic polynomials that are nonnegative on $\R^2$, the three cones $\ell\,A(B)$ of \cref{lem:low-rank}\ref{ext:product}, and the finitely many cones $P_w(B)$ of \cref{prop:finite}. Each summand is a spectrahedral shadow and lies in $P(B)$, by \cref{lem:concave} for the last ones. By \cref{lem:low-rank,prop:finite} the sum contains every extreme ray of $P(B)$, so it is $P(B)$. Hence $P(B)$ is a spectrahedral shadow for every cap, and by the reduction above for every compact convex semialgebraic body $B$. Since $P(B)=\Pol_2(B)$ is the dual of $\CP_2(\cC_B)$, the theorem follows from \ref{S:dual}.
\end{proof}}
\llm{%
\section{Third powers in dimension four}\label{app:rigidity}

This appendix proves part \ref{low:rigid} of \cref{thm:low}.

\begin{theorem}\label{thm:rigidity}
Let $\cC$ be a proper cone of dimension four. Then $\CP_3(\cC)$ is a spectrahedral shadow if and only if $\cC$ is linearly isomorphic to $\Lor_3$.
\end{theorem}

If $\cC\cong\Lor_3$, then $\CP_3(\cC)$ is a spectrahedron by \cref{prop:cubic-positive}. For the converse, suppose that $\CP_3(\cC)$ is a spectrahedral shadow. By \cref{cor:monotone}\ref{mon:order} and \cref{thm:bounds}\ref{bd:strict}, $\cC$ has a compact semialgebraic base $B\subset\R^3$ that is strictly convex, and the bases of $\cC^\circ$ are strictly convex as well. The latter means that every boundary point of $B$ has a unique supporting plane, so that the boundary of $B$ is a surface of class $C^1$.

The proof has two steps. First, the smooth parts of $\partial B$ of positive curvature are pieces of quadrics (\cref{lem:third,lem:quadric}). Second, two different quadrics cannot be joined (\cref{lem:half}). The second step has no analogue in dimension three, where the union of four elliptical discs of \cref{prop:ellipses} is a counterexample.

\subsection{An obstruction from the third derivatives}
We use a variant of the Motzkin polynomial.

\begin{lemma}\label{lem:motzkin}
There is a polynomial on $\R^2$ of the form
\[
 P(x)=\lVert x\rVert^6+P_4(x)+P_2(x)+P_0,\qquad P_i\text{ homogeneous of degree }i,
\]
that is positive on $\R^2$ and is not a sum of squares of polynomials.
\end{lemma}
\begin{proof}
The polynomial $M(s,t)=s^6+t^4+t^2-3s^2t^2$ is nonnegative by the inequality between the arithmetic and the geometric mean. It is a dehomogenisation of the Motzkin form, see \cite[Ex.~3.3 of the preprint]{BKT}. It is not a sum of squares: the exponents of a summand, before squaring, lie in the triangle with the vertices $(3,0),(0,2),(0,1)$, which is half of the Newton polygon of $M$, so a summand is a combination of $s^3,t^2,t,st$, and the coefficient of $s^2t^2$ in the sum of squares would be nonnegative.

The cone of the sums of squares of polynomials of degree at most $3$ in two variables is closed. Hence, for small $\eta>0$, the polynomial obtained from $M$ by replacing $s^6$ with $(s^2+\eta t^2)^3+\eta$ is still not a sum of squares. It is positive. The substitution $s=x_1$, $t=x_2/\sqrt\eta$ gives $P$.
\end{proof}

\begin{lemma}\label{lem:third}
Let $p_0$ be a point of $\partial B$ near which $\partial B$ is real analytic with positive curvature. Choose affine coordinates $(x,y)\in\R^2\times\R$ centred at $p_0$ in which $B$ lies, near $p_0$, above the graph
\[
 y=f(x)=\rho^2+R_3(x)+O(\rho^4),\qquad\rho=\lVert x\rVert,
\]
with a cubic form $R_3$. Then $\rho^2$ divides $R_3$.
\end{lemma}
\begin{proof}
Apply \cref{lem:lift} to the map $x\mapsto(1,x,f(x))^{\otimes3}$, which parametrises the powers of the boundary points near $p_0$. The functions that it provides are analytic at the points of a dense open subset of the analytic part of $\partial B$. The divisibility in the statement does not depend on the choice of the coordinates, and it is a closed condition on the point. So it suffices to prove it at a point where these functions are analytic, and we assume this for $p_0$. Let $U$ be the space of these functions, in the coordinates $x$.

Suppose that $\rho^2$ does not divide $R_3$. Then every binary quartic is of the form
\[
 P_4=\rho^2A_2+R_3A_1
\]
with forms $A_i$ of degree $i$: the two spaces of such products have the dimensions three and two, and they meet only in $0$, because $\rho^2$ is irreducible over $\R$ and does not divide $R_3A_1$. Take $P=\lVert x\rVert^6+P_4+P_2+P_0$ from \cref{lem:motzkin}, decompose $P_4$ in this way, and for $\delta>0$ let
\begin{equation}\label{eq:jet}
 p_\delta(x,y)=y^3+\delta^2\bigl(y\,A_2(x)+(y-\rho^2)A_1(x)\bigr)+\delta^4P_2(x)+\delta^6P_0+\delta^{5/2}\bigl(y-\rho^2-R_3(x)\bigr).
\end{equation}
It is a polynomial of degree $3$ in $(x,y)$. The last term will control the derivative in the direction of $y$, and it disappears in the limit.

\emph{$p_\delta$ is nonnegative on $B$ for small $\delta$.} On the graph,
\[
 p_\delta(x,f(x))=\delta^6P(x/\delta)+O\bigl(\rho^7+\delta^2\rho^5+\delta^{5/2}\rho^4\bigr).
\]
Since $P$ is positive with leading form $\lVert x\rVert^6$, there is $c>0$ with $\delta^6P(x/\delta)\ge c\,(\delta^6+\rho^6)$. The error term divided by $\delta^6+\rho^6$ is $O(\rho+\delta+\sqrt\delta)$, as one sees by distinguishing $\rho\le\delta$ and $\rho\ge\delta$. So $p_\delta>0$ on the graph over a fixed neighbourhood of the origin, for all small $\delta$. Above the graph in this neighbourhood we have $y\ge f(x)\ge\rho^2/2$, and
\[
 \partial_yp_\delta=3y^2+\delta^2(A_2+A_1)+\delta^{5/2}\ \ge\ \tfrac34\rho^4-c'\delta^2\rho+\delta^{5/2}\ \ge\ \delta^{5/2}-c''\delta^{8/3}>0,
\]
where the last but one inequality follows by minimising over $\rho$, with $\rho=\delta^{2/3}\tau$. So $p_\delta>0$ on $B$ near the origin. On the rest of $B$ the coordinate $y$ is bounded below by a positive constant, by strict convexity, and $p_\delta\to y^3$ uniformly.

\emph{Rescaling.} The cubic form with $p_\delta$ as restriction to the base lies in $\COP_3(\cC)$. \Cref{lem:lift} gives $p_\delta(x,f(x))=\sum_jh_{j,\delta}(x)^2$ with $h_{j,\delta}\in U$. Evaluating at $\delta x$ and dividing by $\delta^6$,
\[
 \sum_j\bigl(\delta^{-3}h_{j,\delta}(\delta x)\bigr)^2=\delta^{-6}p_\delta(\delta x,f(\delta x))\ \longrightarrow\ P(x)\qquad(\delta\to0).
\]
By \cref{lem:scale}, with $I$ a point and the weights $1$, $P$ is a sum of squares of polynomials. This contradicts \cref{lem:motzkin}.
\end{proof}

\subsection{Integrating the condition}
The next lemma is a local computation, so that no classification theorem from affine differential geometry is needed.

\begin{lemma}\label{lem:quadric}
Let $y=f(x_1,x_2)$ be a connected analytic graph with positive definite Hessian that satisfies the condition of \cref{lem:third} at every point. Then it lies on a quadric whose homogeneous equation is a nonsingular quadratic form of signature $(1,3)$ or $(3,1)$.
\end{lemma}
\begin{proof}
Write $g_{ij}=\partial_i\partial_jf$, and let indices after a function denote partial derivatives. At each point, the cubic term of the graph over its tangent plane is the cubic form of the third derivatives of $f$, and the quadratic term is the Hessian. The condition of \cref{lem:third} says that the first is divisible by the second:
\begin{equation}\label{eq:pick}
 \partial_kg_{ij}=\alpha_ig_{jk}+\alpha_jg_{ik}+\alpha_kg_{ij}
\end{equation}
for functions $\alpha_1,\alpha_2$. Contracting $i,j$ with the inverse $g^{ij}$ of the Hessian gives $\alpha_k=\frac14\partial_k\log\det g$, so $\alpha$ is a gradient. Differentiate \eqref{eq:pick} with respect to $x_l$ and subtract the same identity with $k$ and $l$ exchanged. Since the third derivatives of $f$ are symmetric, this gives
\[
 H_{il}g_{jk}+H_{jl}g_{ik}-H_{ik}g_{jl}-H_{jk}g_{il}=0,\qquad H_{ij}=\partial_j\alpha_i-\alpha_i\alpha_j .
\]
Contracting $j,k$ with $g^{jk}$ shows $2H=\Tr(g^{-1}H)\,g$. Let $\beta=(\det g)^{-1/4}$. Then $\beta_i=-\beta\alpha_i$ and $\beta_{ij}=-\beta H_{ij}=\kappa\,g_{ij}$ for a function $\kappa$. Differentiating once more and using the symmetry of the third derivatives of $\beta$ and of $f$ gives $\kappa_lg_{ij}=\kappa_ig_{lj}$, and contracting with $g^{ij}$ gives $\kappa_l=0$. So $\kappa$ is constant.

If $\kappa=0$, then $\beta$ is affine, and \eqref{eq:pick} gives that all third derivatives of $\beta f$ vanish. So $\beta f=R$ is a polynomial of degree at most $2$, and the graph lies on the quadric $\beta(x)\,y-R(x)=0$. If $\kappa\ne0$, then $\beta=\kappa f+\ell$ with $\ell$ affine, and \eqref{eq:pick} gives that all third derivatives of $\beta^2$ vanish. So $\beta^2=R$ is a polynomial of degree at most $2$, and the graph lies on the quadric $(\kappa y+\ell(x))^2-R(x)=0$.

In both cases the derivative of the equation with respect to $y$ is a nonzero multiple of $\beta$ on the graph, so it does not vanish there. Hence a point of the graph gives a null vector $z$ of the homogeneous equation at which the differential is not zero, and on the tangent hyperplane at $z$, modulo $z$, the form is definite, because the Hessian of $f$ is. Completing $z$ to a hyperbolic plane shows that the form is nonsingular of signature $(1,3)$ or $(3,1)$.
\end{proof}

\subsection{A hemisphere cannot occur}
\begin{lemma}\label{lem:half}
For $\theta>0$ let
\[
 L_\theta=\bigl\{(a,x,z,b)\in\R^4:\ a\ge0,\ b\ge0,\ ab\ge x^2+z^2+\theta\max(0,-x)^2\bigr\}.
\]
Then $\CP_3(L_\theta)$ is not a spectrahedral shadow.
\end{lemma}

The cone $L_\theta$ is proper and convex: it consists of two halves of Lorentz cones, glued along $x=0$.

\begin{proof}
\emph{The face.} The cubic form $(a+b)(ab-x^2-z^2)$ is nonnegative on $L_\theta$, and its zeros are the points with $ab=x^2+z^2$ and $x\ge0$. In the chart $a=1$ the face that it exposes is generated by
\[
 \phi(x,z)=(1,\,x,\,z,\,x^2+z^2)^{\otimes3},\qquad x\ge0,
\]
and by the cube of $(0,0,0,1)$, which is the limit of $z^{-6}\phi(0,z)$ for $z\to\infty$. This is the cone of the moments of order at most $3$ of the measures on a closed hemisphere. Let $\mathcal A$ be the span of the entries of $\phi$. Every $p\in\mathcal A$ that is nonnegative on the half-plane $x\ge0$ comes from a functional that is nonnegative on the face. The space $\mathcal A$ is invariant under the maps $(x,z)\mapsto(\lambda x,z_0+\lambda z)$, $\lambda>0$, and their inverses, which preserve the half-plane.

\emph{Sums of squares.} Suppose that the face is a spectrahedral shadow, and apply \cref{lem:lift} to $\phi$ on $x>0$. By \cref{lem:regularity}, with $z$ in the role of the variable along the boundary and $x$ in the role of the distance to it, there are $z_0\in\R$ and an even integer $m\ge2$ such that $h(w^m,z)$ extends analytically from $w>0$ to a neighbourhood of $(0,z_0)$, for all functions $h$ of the lift. Let $p\in\mathcal A$ be nonnegative on $x\ge0$. Composing $p$ with the inverse of the map above, applying the lift, and evaluating at $(\epsilon^mw^m,\,z_0+\epsilon^mz)$ with $\lambda=\epsilon^m$ gives
\[
 p(w^m,z)=\sum_jh_{j,\epsilon}\bigl((\epsilon w)^m,\ z_0+\epsilon^mz\bigr)^2\qquad(w>0).
\]
By \cref{lem:scale}, with the weights $(1,m)$ for $(w,z)$, the polynomial $p(w^m,z)$ is a sum of squares of polynomials.

\emph{A witness.} Let $\Delta=(x-2)^2+z^2-1$ and $p_t=x\,\Delta^2+t\,\Delta+t^2$ for $t>0$. Since $\Delta=(x^2+z^2)-4x+3$ is a linear combination of the functions $1,x,z,x^2+z^2$, we have $p_t\in\mathcal A$. It is nonnegative on $x\ge0$: if $\Delta\ge0$ all terms are nonnegative, and if $\Delta<0$ then $x>1$ and $p_t\ge\Delta^2+t\Delta+t^2$.

Suppose that $p_t(w^m,z)=\sum_jq_j^2$ with real polynomials $q_j$; their degree is at most $5m/2$. On the real curve $\Delta(w^m,z)=0$, on which $1\le w^m\le3$, we have $p_t=t^2$. At $w=0$ we have $p_t(0,z)=t\,(3+z^2)+t^2$, and $\partial_zp_t(0,z)=2tz$. The curve and the line $w=0$ meet at the complex point $(0,\zeta)$ with $\zeta=i\sqrt3$. A polynomial that vanishes on the real curve is divisible by $\Delta(w^m,z)$, which is monic of degree two in $z$ with two real roots for $1<w^m<3$; so its value at $(0,\zeta)$ is controlled by its restriction to the real curve, as in \eqref{eq:disc-restriction}. As in the proofs of \cref{prop:ternary,prop:disc} we obtain
\[
 12\,t^2=\lvert\partial_zp_t(0,\zeta)\rvert^2\le c\,t^2\cdot t
\]
with a constant $c$ that depends only on $m$. This is impossible for small $t$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:rigidity}}{Theorem G.1}}
\emph{The boundary is covered by quadrics.} The points near which $\partial B$ is analytic with positive curvature form a dense open semialgebraic subset of $\partial B$: the analytic points form a dense open subset by semialgebraic stratification, and every open piece of it contains a point of positive curvature by the argument with the normal map in the proof of \cref{lem:curvature}. By \cref{lem:third,lem:quadric} every connected piece of this set that is a graph lies on a quadric of signature $(1,3)$. Finitely many such pieces cover the set up to closure, so $\partial B$ is covered by finitely many quadrics. We do not distinguish between proportional equations.

\emph{Two quadrics meet along an arc.} Suppose that two different quadrics occur. Stratify $\partial B$ into finitely many points, arcs and open pieces, each open piece lying on one quadric. Removing the points leaves the sphere $\partial B$ connected, so there are two open pieces on different quadrics, with matrices $Q_1\ne Q_2$, that meet along an arc. Choose a point $p_0$ in the relative interior of this arc that lies on no other arc.

Since $\partial B$ is of class $C^1$, the two quadrics have the same tangent plane at the points of the arc. So $Q_2z=\lambda(z)\,Q_1z$ for the vectors $z=(1,p)$ with $p$ on the arc. The number $\lambda(z)$ depends continuously on $z$ and is an eigenvalue of $Q_1^{-1}Q_2$, so it is constant, equal to $\lambda\ne0$. The arc is not contained in a line, because $B$ is strictly convex, so the vectors $z$ span a space of dimension at least three, and $Q_2-\lambda Q_1$ has rank one. Hence, after scaling, the two equations differ by a nonzero multiple of the square of a linear form that vanishes on the arc. The plane on which this form vanishes is not the tangent plane at $p_0$, because a tangent plane meets $B$ in one point.

\emph{The local form.} Choose affine coordinates $(x,z,y)$ centred at $p_0$ with tangent plane $y=0$, and normalise both equations to have the same derivative with respect to $y$ at $p_0$. Then the two pieces are graphs over the tangent plane whose quadratic terms differ by a nonzero multiple of the square of a linear form in $(x,z)$. After a linear change of $(x,z)$, the smaller quadratic term is $x^2+z^2$ and the larger one is $x^2+z^2+\theta x^2$ with $\theta>0$, on the side that is tangent to $x<0$. So near $p_0$ the boundary of $B$ is the graph
\[
 y=x^2+z^2+\theta\max(0,-x)^2+O\bigl(\lVert(x,z)\rVert^3\bigr).
\]
Here the plane that separates the two pieces has an equation $x+c\,y=0$, so the two descriptions of the sides differ only where $\lvert x\rvert=O(\lVert(x,z)\rVert^2)$, and there the term $\theta x^2$ is of fourth order.

\emph{The contradiction.} The rescaling in the proof of \cref{lem:curvature} applies to this graph as well: its leading term is homogeneous of degree two and bounded below by $x^2+z^2$, so the same estimates show that the cones $T_\epsilon\cC$ converge to the cone $L_\theta$ of \cref{lem:half}. By \cref{lem:limits}, $\CP_3(L_\theta)$ would be a spectrahedral shadow, which contradicts \cref{lem:half}.

\emph{Conclusion.} So one quadric, of signature $(1,3)$, contains $\partial B$. The rays through the points of $\partial B$ form a topological sphere in the set of the null rays of this quadric, which is itself a sphere of dimension two. By invariance of domain the two coincide. Hence the boundary of $\cC$ is one of the two sheets of the null cone, and $\cC$ is linearly isomorphic to $\Lor_3$. \qed}
\llm{%
\section{A third power in dimension three: four ellipses}\label{app:ellipses}

In dimension four, a third power is a spectrahedral shadow only for the Lorentz cone (\cref{thm:rigidity}). In dimension three this is not so. The sum construction in the proof of \cref{prop:poly} works whenever a cone is a finite union of cones whose powers are spectrahedral shadows. For third powers the union must in addition respect the strict convexity required by \cref{thm:bounds}\ref{bd:strict}. In \cref{fig:ellipses} consecutive arcs meet with a common tangent.

\begin{proposition}\label{prop:ellipses}
Let $\mathcal V=\{\pm e_1,\pm e_2\}\subset\R^2$ and
\[
 E_v=\bigl\{x\in\R^2:\ \lVert x\rVert^2+(\langle v,x\rangle-1)^2\le2\bigr\},\qquad B=\bigcup_{v\in\mathcal V}E_v .
\]
Then $B$ is a strictly convex body with boundary of class $C^1$. The proper cone $\cC=\cone(\{1\}\times B)$ is not linearly isomorphic to $\Lor_2$, and $\CP_3(\cC)$ is a spectrahedral shadow.
\end{proposition}

\begin{figure}[htb]
\centering
\color{llmcolor}
\begin{tikzpicture}[scale=2.1]
  \pgfmathsetmacro{\rx}{sqrt(3)/2}
  \pgfmathsetmacro{\ry}{sqrt(3/2)}
  \pgfmathsetmacro{\anglejoin}{atan(sqrt(2))}
  \foreach \angle in {0,90,180,270}{
    \begin{scope}[rotate=\angle]
      \fill[llmcolor!6] (.5,0) ellipse [x radius=\rx,y radius=\ry];
    \end{scope}
  }
  \foreach \angle in {0,90,180,270}{
    \begin{scope}[rotate=\angle]
      \draw[llmcolor!42,thin] (.5,0) ellipse [x radius=\rx,y radius=\ry];
      \draw[llmcolor,line width=1.3pt] (1,-1) arc[start angle=-\anglejoin,end angle=\anglejoin,x radius=\rx,y radius=\ry];
      \fill[llmcolor] (1,1) circle (.9pt);
    \end{scope}
  }
  \draw[llmcolor,dashed] (.45,1.55)--(1.55,.45);
  \node[anchor=south west,inner sep=1pt] at (1.08,1.08) {\small $(1,1)$};
  \node[right] at (1.4,0) {\small $E_{e_1}$};
  \node[left] at (-1.4,0) {\small $E_{-e_1}$};
  \node[above] at (0,1.4) {\small $E_{e_2}$};
  \node[below] at (0,-1.4) {\small $E_{-e_2}$};
\end{tikzpicture}
\caption{The four elliptical discs of \cref{prop:ellipses}. The heavy arcs form the boundary of their union $B$. The dashed line is the common tangent of two of them at $(1,1)$.}
\label{fig:ellipses}
\end{figure}

\begin{proof}
\emph{Supporting lines.} In coordinates $x_\parallel,x_\perp$ parallel and perpendicular to $v$, the disc $E_v$ is the ellipse
\[
 2\bigl(x_\parallel-\tfrac12\bigr)^2+x_\perp^2\le\tfrac32 .
\]
Its support function in a unit direction $\nu$ is therefore $h(\langle\nu,v\rangle)$ with
\[
 h(\tau)=\tfrac12\Bigl(\tau+\sqrt{3\,(2-\tau^2)}\Bigr).
\]
Let $H$ be the convex hull of $B$. By symmetry it suffices to consider $\nu=(\alpha,\beta)$ with $\alpha\ge\beta\ge0$. Since $h(\tau)-h(-\tau)=\tau$, the largest of the four support functions is $h(\alpha)$ or $h(\beta)$. Using $\alpha^2+\beta^2=1$,
\[
 2\bigl(h(\alpha)-h(\beta)\bigr)=(\alpha-\beta)\left(1-\frac{\sqrt3\,(\alpha+\beta)}{\sqrt{\alpha^2+2\beta^2}+\sqrt{\beta^2+2\alpha^2}}\right).
\]
By the triangle inequality for the vectors $(\alpha,\sqrt2\beta)$ and $(\beta,\sqrt2\alpha)$, the denominator is at least $\sqrt3(\alpha+\beta)$, with strict inequality if $\alpha>\beta$. So for $\alpha>\beta$ the supporting line of $H$ with normal $\nu$ touches only $E_{e_1}$. For $\alpha=\beta$ the two discs $E_{e_1}$ and $E_{e_2}$ touch the line $x_1+x_2=2$ at the same point $(1,1)$.

\emph{Convexity.} Hence every supporting line of $H$ meets $H$ in one point, and this point lies in $B$. So $H$ is strictly convex and $\partial H\subset B$. Each disc contains the origin in its interior, so the segment from the origin to a point of $\partial H$ lies in one of the discs. These segments cover $H$, and $B=H$. The four arcs of $\partial B$ are smooth and have the same tangents at the four points $(\pm1,\pm1)$ where they meet, so $\partial B$ is of class $C^1$.

\emph{Not a Lorentz cone.} Every base of $\Lor_2$ is an elliptical disc. If $\cC$ were isomorphic to $\Lor_2$, then $B$ would be one. It is invariant under the rotation by $\pi/2$, so it would be a round disc centred at the origin. But the support function of $B$ takes the values $h(1)=(1+\sqrt3)/2$ and $h(1/\sqrt2)=\sqrt2$, which differ.

\emph{The lift.} Let $\cC_v=\cone(\{1\}\times E_v)$. An affine isomorphism of the unit disc onto $E_v$ gives a linear isomorphism of $\Lor_2$ onto $\cC_v$. Since $\cC=\bigcup_v\cC_v$, grouping the generators gives
\[
 \CP_3(\cC)=\sum_{v\in\mathcal V}\CP_3(\cC_v).
\]
Each summand is a spectrahedron by \cref{prop:cubic-positive}, and the sum is a spectrahedral shadow by \ref{S:image}.
\end{proof}

By \cref{thm:bounds}\ref{bd:quartic}, the fourth power of this cone is not a spectrahedral shadow.}
\llm{%
\section{One exponent for each form, but none for all}\label{app:powers}

The proof of \cref{prop:ternary} chooses the exponent $m$ first and the cubic $F_t$ afterwards. We show that for the family \eqref{eq:cubic} this cannot be avoided: every single $F_t$ becomes a sum of squares after a substitution of even powers. The statement holds in any number of variables.

For a polynomial $p=\sum_\alpha c_\alpha X^\alpha$ in $d$ variables let $N(p)$ be its Newton polytope, the convex hull of the exponents $\alpha$ with $c_\alpha\ne0$. For a non-empty face $\Phi$ of $N(p)$, including $N(p)$ itself, let $p_\Phi=\sum_{\alpha\in\Phi}c_\alpha X^\alpha$. We say that $p$ is \emph{positive on all faces} if every $p_\Phi$ is positive on the open orthant $(0,\infty)^d$.

\begin{theorem}\label{thm:individual}
If $p$ is positive on all faces, then there is an even integer $m\ge2$ such that $p(x_1^m,\dots,x_d^m)$ is a sum of squares of real polynomials.
\end{theorem}

The proof uses the integral representation of the continuous exponentially convex functions on an open convex set \cite[Thm.~6.4 of the preprint]{ScottSokal}. The following lemma deals with the fact that our functions are at first defined only at rational points and need not be continuous at the boundary.

\begin{lemma}\label{lem:laplace}
Let $N\subset\R^d$ be a polytope with rational vertices and let $\eta:N\cap\Q^d\to[0,\infty)$ be bounded. Suppose that
\begin{equation}\label{eq:midpoint}
 \Bigl(\eta\bigl(\tfrac{\alpha_i+\alpha_j}2\bigr)\Bigr)_{i,j=1}^k\succeq0
\end{equation}
for every finite list $\alpha_1,\dots,\alpha_k$ of rational points of $N$. Let $p=\sum_\alpha c_\alpha X^\alpha$ have its exponents in $N$, and suppose that $\sum_{\alpha\in\Phi}c_\alpha X^\alpha$ is positive on the open orthant for every non-empty face $\Phi$ of $N$. If $\eta\ne0$, then $\sum_\alpha c_\alpha\eta(\alpha)>0$.
\end{lemma}
\begin{proof}
\emph{The interior.} The minors of size two in \eqref{eq:midpoint} give $\eta\bigl(\frac{\alpha+\beta}2\bigr)^2\le\eta(\alpha)\eta(\beta)$, so $\eta$ is midpoint convex. A bounded midpoint convex function on the rational points of the relative interior of $N$ is locally Lipschitz: if $\alpha,\beta$ are close and $\alpha+2^k(\beta-\alpha)$ still lies in a fixed ball inside $N$, then $\eta(\beta)-\eta(\alpha)\le2^{-k}\sup\eta$, and one can take $2^{-k}=O(\lVert\alpha-\beta\rVert)$. So $\eta$ extends continuously to the relative interior, and \eqref{eq:midpoint} holds there for real points. By the integral representation there are a rational point $o$ in the relative interior and a positive measure $\mu$ on the dual of the space of translations of the affine hull of $N$, with
\[
 \eta(\alpha)=\int e^{\langle\lambda,\alpha-o\rangle}\,d\mu(\lambda)
\]
for $\alpha$ in the relative interior. The measure is finite, of mass $\eta(o)$. Let $\eta_N(\alpha)$ be the same integral for all $\alpha\in N$. For a boundary point $\alpha$, Fatou's lemma along the segment from $o$ to $\alpha$ gives $\eta_N(\alpha)\le\sup\eta$. The integrand is convex in $\alpha$, so at a convex combination of finitely many points of $N$ it is at most the sum of its values at these points, which is integrable. By dominated convergence, $\eta_N$ is therefore continuous along every family of convex combinations of finitely many fixed points of $N$ whose weights depend continuously on a parameter. Extending each $\lambda$ to a linear functional on $\R^d$, we get
\[
 \sum_\alpha c_\alpha\eta_N(\alpha)=\int e^{-\langle\lambda,o\rangle}\,p\bigl(e^{\lambda_1},\dots,e^{\lambda_d}\bigr)\,d\mu(\lambda),
\]
which is nonnegative, and positive if $\mu\ne0$.

\emph{The remainder.} Let $\eta'=\eta-\eta_N$ on $N\cap\Q^d$. It vanishes in the relative interior. We claim that $\eta'$ satisfies \eqref{eq:midpoint}; in particular $0\le\eta'\le\eta$. Given a list $\alpha_1,\dots,\alpha_k$ and coefficients $\xi_i$, apply \eqref{eq:midpoint} for $\eta$ to the list of the $2k$ points $\alpha_i$ and $\alpha_i^\epsilon=(1-\epsilon)\alpha_i+\epsilon\,o$, with rational $\epsilon>0$ and the coefficients $\xi_i$ and $-\xi_i$. All midpoints that involve a point $\alpha_i^\epsilon$ lie in the relative interior, where $\eta=\eta_N$, and for $\epsilon\to0$ the values of $\eta_N$ at these midpoints tend to $\eta_N\bigl(\frac{\alpha_i+\alpha_j}2\bigr)$, by the continuity just shown. The limit of the quadratic form is $\sum_{i,j}\xi_i\xi_j\,\eta'\bigl(\frac{\alpha_i+\alpha_j}2\bigr)$, which is therefore nonnegative.

\emph{The faces.} We now repeat the construction on the faces, in the order of decreasing dimension. Suppose that the remainder $\eta'$ satisfies \eqref{eq:midpoint} and vanishes outside the union of the faces of dimension at most $k$. For each face $\Phi$ of dimension $k$, the first step applied to $\Phi$ and to the restriction of $\eta'$ gives a function $\eta_\Phi$ on $\Phi$, which we extend by zero to $N$, with
\[
 \sum_{\alpha}c_\alpha\eta_\Phi(\alpha)=\sum_{\alpha\in\Phi}c_\alpha\eta_\Phi(\alpha)\ge0,
\]
and with strict inequality if $\eta_\Phi\ne0$, by the assumption on the face $\Phi$. The new remainder $\eta''=\eta'-\sum_\Phi\eta_\Phi$ vanishes outside the union of the faces of dimension at most $k-1$. It satisfies \eqref{eq:midpoint}: given a list $\alpha_i$ with coefficients $\xi_i$, add for each face $\Phi$ of dimension $k$ a copy of the points $\alpha_i\in\Phi$, moved slightly towards a rational point in the relative interior of $\Phi$, with the coefficients $-\xi_i$. The midpoint of a moved point of $\Phi$ and a point outside $\Phi$, and the midpoint of two moved points of different faces, lie in the relative interior of a face of dimension larger than $k$, where $\eta'$ vanishes. For the midpoints inside one face $\Phi$ the computation of the previous step applies. Since a midpoint $\frac{\alpha_i+\alpha_j}2$ lies in a face if and only if $\alpha_i$ and $\alpha_j$ do, the limit of the quadratic form is the one of $\eta''$.

\emph{Conclusion.} After the step for $k=0$ the remainder is zero; at a vertex $\alpha$ the function $\eta_\Phi$ is the value of the remainder there, and $c_\alpha>0$. So $\eta$ is the sum of $\eta_N$ and of the functions $\eta_\Phi$ over all proper faces $\Phi$, and $\sum_\alpha c_\alpha\eta(\alpha)$ is the sum of the corresponding nonnegative numbers. If it were zero, all these functions would vanish, and $\eta=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:individual}]
Let $N=N(p)$. Fix a triangulation of $N$ that uses only the vertices of $N$. For a positive integer $M$ let $S_M$ be the set of the points of $N$ whose barycentric coordinates in a simplex of the triangulation are multiples of $1/M$. If $M$ is sufficiently divisible, then $S_M$ contains the exponents of $p$.

Consider the functions $X^\beta$, with real exponents $\beta$, on the open orthant; they are linearly independent. Let $\Sigma_M$ be the cone of the sums of squares of elements of the span of the functions $X^{\alpha/2}$, $\alpha\in S_M$. It is a cone in the span of the functions $X^{(\alpha+\alpha')/2}$, $\alpha,\alpha'\in S_M$, and it is closed, because a sum of squares of real functions vanishes only if every term does. The points of $S_M$ lie in $M^{-1}\Z^d$, so the substitution $X_i=x_i^{2M}$ turns $X^{\alpha/2}$ into the monomial $x^{M\alpha}$. Hence if $p\in\Sigma_M$, then $p(x_1^{2M},\dots,x_d^{2M})$ is a sum of squares of polynomials.

Suppose that the theorem fails for $p$. Then $p\notin\Sigma_M$ for all sufficiently divisible $M$, and there is a linear functional $\Lambda_M$ that is nonnegative on $\Sigma_M$ and negative at $p$. Let $\eta_M(\beta)=\Lambda_M(X^\beta)$. The matrix $\bigl(\eta_M\bigl(\frac{\alpha+\alpha'}2\bigr)\bigr)_{\alpha,\alpha'\in S_M}$ is positive semidefinite. Its diagonal entries $\eta_M(\alpha)$ are nonnegative and not all zero, because otherwise the matrix and $\Lambda_M$ would vanish. Normalise $\Lambda_M$ such that $\max_{\alpha\in S_M}\eta_M(\alpha)=1$.

The maximum is attained at a vertex of $N$. Indeed, a point $\alpha\in S_M$ that is not a vertex is the midpoint of two different points $\alpha',\alpha''\in S_M$, obtained by moving $1/M$ between two positive barycentric coordinates in the two directions. The minor of size two gives $\eta_M(\alpha)^2\le\eta_M(\alpha')\eta_M(\alpha'')$, so if the maximum is attained at $\alpha$ it is attained at $\alpha'$ and $\alpha''$ too. A point of largest Euclidean norm among those where the maximum is attained is therefore a vertex.

For $M=j!$ the sets $S_M$ increase to the set of all rational points of $N$. A diagonal subsequence gives a function $\eta$ on $N\cap\Q^d$ with $0\le\eta\le1$, which is $1$ at a vertex and satisfies \eqref{eq:midpoint}, because every finite list and its midpoints lie in $S_M$ for large $M$. Moreover $\sum_\alpha c_\alpha\eta(\alpha)\le0$, as a limit of the numbers $\Lambda_M(p)<0$. This contradicts \cref{lem:laplace}.
\end{proof}

\begin{corollary}\label{cor:fixed}
For every $t>0$ there is an even integer $m$ such that $F_t(x^m,y^m,z^m)$ is a sum of squares, where $F_t$ is the cubic \eqref{eq:cubic}. The smallest such $m$ tends to infinity as $t\to0$.
\end{corollary}
\begin{proof}
The monomials of $F_t$ are $X^3,X^2Y,X^2Z,XY^2,XYZ,XZ^2,YZ^2,Z^3$, so its Newton polygon has the vertices $X^3,XY^2,YZ^2,Z^3$. The restrictions of $F_t$ to its four edges are
\[
 X(X-Y)^2+t^2X^3,\qquad XY^2+t\,YZ^2,\qquad t\,Z^2(Y+Z),\qquad F_t(X,0,Z).
\]
The first three are positive on the open orthant, and so are $F_t$ and $F_t(X,0,Z)$, by the inequalities in the proof of \cref{prop:ternary}, which are strict there. The coefficients $1+t^2,1,t,t$ at the vertices are positive. So $F_t$ is positive on all faces, and \cref{thm:individual} applies. By the proof of \cref{prop:ternary}, for every even $m$ the form $F_t(x^m,y^m,z^m)$ is not a sum of squares when $t$ is small, so the smallest exponent tends to infinity.
\end{proof}}

\end{document}